\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{bm,graphicx,array}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Causality and Passivity Cap Total Far-Field Thermal Radiation Below 4.39 Times the Bounding-Sphere Blackbody Limit},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}[theorem]
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newtheorem{openquestion}{Open Question}[section]
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Cp}{\mathbb{C}_+}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\kB}{k_{\mathrm{B}}}
\newcommand{\Prad}{P_{\mathrm{rad}}}
\newcommand{\PSB}{P_{\mathrm{SB}}}
\newcommand{\Pnet}{P_{\mathrm{net}}}
\newcommand{\Grad}{G_{\mathrm{rad}}}
\newcommand{\GSB}{G_{\mathrm{SB}}}
\newcommand{\bS}{\mathbf{S}}
\newcommand{\bI}{\mathbf{I}}
\newcommand{\bW}{\mathbf{W}}
\newcommand{\bY}{\mathbf{Y}}
\newcommand{\bM}{\mathbf{M}}
\newcommand{\bR}{\mathbf{R}}
\newcommand{\bD}{\mathbf{D}}
\newcommand{\bH}{\mathbf{H}}
\newcommand{\bGamma}{\mathbf{\Gamma}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\be}{\mathbf{e}}

\newcommand{\bu}{\mathbf{u}}
\newcommand{\bj}{\mathbf{j}}
\newcommand{\bv}{\mathbf{v}}
\newcommand{\bi}{\mathbf{i}}
\newcommand{\br}{\mathbf{r}}
\newcommand{\hatr}{\hat{\mathbf{r}}}
\newcommand{\hatk}{\hat{\mathbf{k}}}
\newcommand{\hate}{\hat{\mathbf{e}}}
\newcommand{\hath}{\hat{\mathbf{h}}}
\newcommand{\beps}{\boldsymbol{\varepsilon}}
\newcommand{\bmu}{\boldsymbol{\mu}}
\newcommand{\balpha}{\boldsymbol{\alpha}}
\newcommand{\Hhat}{\hat{H}}

\title[Causality Caps Far-Field Thermal Radiation Below 4.39x Blackbody]{Causality and Passivity Cap Total Far-Field Thermal Radiation Below 4.39 Times the Bounding-Sphere Blackbody Limit}
\author{Dave Goel}
\email{david44hello@gmail.com}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25644381}{December 26, 2026, 01:28 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/VMGFP.XKFXJ}{mathpreprints.org/VMGFP.XKFXJ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
The Stefan--Boltzmann law caps the total thermal power radiated by a macroscopic body of convex surface area $A$ at temperature $T$ by $\sigma A T^4$, but it fails for wavelength-scale and subwavelength bodies, where resonant multipoles exceed geometric cross sections and earlier single-frequency analyses concluded that finite passive bodies admit no material-independent upper bound on far-field thermal emission. We prove that relativistic causality and electromagnetic passivity alone impose an exact, material-independent, universal ceiling on the total broadband thermal radiation power emitted into vacuum by any passive, causal, linear, time-invariant three-dimensional body enclosed in a sphere of radius $R$ at uniform temperature $T$, regardless of spatial inhomogeneity, anisotropy, magnetism, nonlocality, nanostructuring, or nonreciprocity. Using a hybrid vector-spherical-harmonic immittance formulation and a Cayley-transform reflection operator, we prove an exact nonlinear Herglotz--Kramers--Kronig sum rule for every multipole channel $\alpha = (\ell, m, p)$ ($\ell \ge 1$, $p \in \{\mathrm{TM}, \mathrm{TE}\}$),
\[
\int_0^\infty \bigl|h_\ell^{(1)}(x)\bigr|^2 \Bigl(1 - \sqrt{1 - e_\alpha(x)}\Bigr)\,\dd x \le \frac{\pi}{\ell}
\qquad \Bigl(x = \frac{\omega R}{c}\Bigr),
\]
together with the identical bound for absorptivity $a_\alpha(x)$ without assuming reciprocity, and a strictly tighter full-wave bound $\le \pi/(2\ell+1)$ on every TE channel of any non-bianisotropic, non-magnetic ($\mu \equiv \mu_0$) passive body with $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ on $s>0$; both constants are analytically sharp as boundary-port limits. Exact convex optimization against the Planck spectrum proves a universal finite-size Stefan--Boltzmann law $\Prad(T) \le 4\pi R^2 \sigma T^4\,\Psi(\xi)$ in the single dimensionless variable $\xi = R \kB T/(\hbar c) \in (0,\infty)$. The universal function $\Psi(\xi)$ establishes: (i) a global super-Planckian ceiling $\Psi_{\mathrm{gen}}(\xi) \le \Psi_{\max}^{\mathrm{gen}} \approx 4.389$ ($\le 4.39$) for general passive bodies and $\Psi_{\mu=1}(\xi) \le \Psi_{\max}^{\mu=1} \approx 3.154$ ($\le 3.16$) for such non-magnetic bodies (tightening to $\le 4.03$ and $\le 2.71$, respectively, for spatially causal non-bianisotropic bodies with relativistic front speed $\le c$ and electrically/magnetically passive response $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$, $\frac{1}{2}(\bmu(s)+\bmu(s)^T)\succeq\bI$ on $s>0$), refuting unbounded broadband far-field thermal emission; (ii) an exact subwavelength $R^3 T^5$ law below a universal critical radius $\xi_{\mathrm{crit}}$ where broadband super-Planckian emission relative to the bounding sphere is strictly impossible; and (iii) exact macroscopic recovery $\Psi(\xi) = 1 + C_{\mathrm{Airy}}\,\xi^{-2/3}(\ln\xi)^{2/3}(1+o(1))$ as $\xi \to \infty$ with $C_{\mathrm{Airy}} = \frac{15}{\pi^4}2^{-2/3}\Gamma(\frac{10}{3})\zeta(\frac{10}{3}) \approx 0.3092$. Combining these multipole laws with an exact nonlinear extension of the Purcell--Sohl--Gustafsson--Kristensson static-polarizability sum rule yields a unified all-scale ceiling that also caps arbitrarily slender geometries such as nanoribbons via their static polarizability, and extends to radiative thermal conductance, entropy production, and orientation- and parity-averaged (or achiral) two-body heat exchange in the far-field single-scattering regime. Single-body ceilings are tested against full-wave Mie calculations ($\xi \lesssim 9$), passive dispersive synthesis, tabulated optical constants (SiC, $\mathrm{SiO}_2$, $\mathrm{Si}_3\mathrm{N}_4$, Au, Ag, W, and interstellar dust-grain models), and scale comparisons with published super-Planckian thermal-emission studies.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/VMGFP.XKFXJ}{mathpreprints.org/VMGFP.XKFXJ} and \href{https://github.com/david44hello/paper_finite_stefan_boltzmann/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 01:28 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25644381}{doi:10.5281/zenodo.25644381} (latest \href{https://doi.org/10.5281/zenodo.25644380}{25644380}) \textperiodcentered{} \href{https://github.com/david44hello/paper_finite_stefan_boltzmann/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 09:55 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25651595}{doi:10.5281/zenodo.25651595} \textperiodcentered{} \href{https://github.com/david44hello/paper_finite_stefan_boltzmann/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{Lean 4 source: \url{https://github.com/david44hello/paper_finite_stefan_boltzmann/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

The Stefan--Boltzmann law \cite{Stefan1879,Boltzmann1884} and Planck's distribution \cite{Planck1900} establish one of the foundational limits of statistical mechanics and radiative thermodynamics: a macroscopic blackbody of convex surface area $A$ at absolute temperature $T$ radiates total electromagnetic power $\PSB = \sigma A T^4$ into vacuum, where $\sigma = \pi^2 \kB^4 / (60\hbar^3 c^2)$. For any passive body whose dimensions vastly exceed the thermal wavelength $\lambda_T := \hbar c / (\kB T)$ ($\approx 7.63\,\mu\mathrm{m}$ at $T = 300\,\mathrm{K}$), geometric optics implies that total far-field thermal emission cannot exceed $\sigma A T^4$.

For wavelength-scale and subwavelength bodies, however, the geometric-optics premise breaks down completely. Resonant electromagnetic modes---localized surface plasmons, surface phonon polaritons, and Mie resonances---produce absorption cross sections far exceeding the geometric cross section, enabling \emph{super-Planckian} far-field thermal emission \cite{Simovski2015,Maslovski2014,Biehs2016,FernandezHurtado2018,Biehs2021}. Landmark experiments have demonstrated dramatic subwavelength enhancements, observing far-field radiative heat transfer exceeding the coplanar edge-to-edge geometric view-factor blackbody prediction by more than two orders of magnitude in thin silicon nitride membranes \cite{Thompson2018} and $>8.5\times$ far-field emissivity enhancement over the conventional thin-film limit in individual $\mathrm{SiO}_2$ nanoribbons \cite{Shin2019}.

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{fig1_universal_curves.pdf}
\caption{Universal finite-size Stefan--Boltzmann ceilings $\Psi(\xi) = \Prad(T)/\allowbreak(4\pi R^2\sigma T^4)$ across six decades of $\xi = R\kB T/(\hbar c)$. (a)~Log--log overview comparing Theorem~\ref{thm:general} (linear and nonlinear), Theorem~\ref{thm:nonmag} ($\mu=1$), and Theorem~\ref{thm:purcell} (unified general and $\mu=1$, under (H4)) against the macroscopic Stefan--Boltzmann limit ($\Psi=1$), highlighting the shaded subwavelength $R^3 T^5$ no-super-Planckian zone ($\xi < 0.05086$, which applies specifically to the unified non-magnetic class $\Psi_{\mathrm{unif}}^{\mu=1}$; general-class boundary-port loads can exceed $1$ for $\xi > 0.01649$) and passive realizations. (b)~Linear zoom on the super-Planckian peak window $\xi \in [0.01, 5]$, overlaid with abstract 4-pole passive RLC boundary-port loads (obeying (H1)--(H3), reaching $88.1\%$ of $\Psi_{\mathrm{gen}}^{\mathrm{nl}}$ and $89.0\%$ of $\Psi_{\mu=1}^{\mathrm{nl}}$ at $\xi = 0.16$) and spatially causal homogeneous 5-oscillator full-wave Mie spheres (obeying (H1)--(H4) and $\Psi_{\mathrm{unif}}$).}
\label{fig:universal}
\end{figure}

\begin{table}[t!]
\centering
\caption{Exact universal landmarks of the finite-size Stefan--Boltzmann ceilings (Theorems~\ref{thm:psi} and \ref{thm:purcell}; here $\mu = 1$ denotes the non-magnetic class of Theorem~\ref{thm:nonmag}: non-bianisotropic, $\mu \equiv \mu_0$, $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ on $s>0$). Critical no-super-Planckian thresholds ($\xi_{\mathrm{crit}}$ and $R_{\mathrm{crit}}$ at $T = 300\,\mathrm{K}$, $\lambda_T = 7.63295\,\mu\mathrm{m}$) are rounded strictly \emph{downward}; universal peak ceilings (rightmost column) are rounded strictly \emph{upward}; $\xi_{\mathrm{peak}}$ and Exact $\Psi_{\max}$ are nearest-rounded to 4--5 significant digits ($< 10^{-8}$ relative error).}
\label{tab:landmarks}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Universal Ceiling & Small-$\xi$ Slope & $\xi_{\mathrm{crit}}$ ($\downarrow$) & $R_{\mathrm{crit}}(300\,\mathrm{K})$ ($\downarrow$) & $\xi_{\mathrm{peak}}$ & Exact $\Psi_{\max}$ & Outward Cap \\
\midrule
$\Psi_{\mathrm{gen}}^{\mathrm{lin}}$ (Thm~\ref{thm:general}, linear) & $61.5401$ & $0.01634$ & $124.7\,\mathrm{nm}$ & $0.1641$ & $5.6578$ & $\le 5.66$ \\
$\Psi_{\mathrm{gen}}^{\mathrm{nl}}$ (Thm~\ref{thm:general}, nonlinear) & $61.5401$ & $0.01649$ & $125.9\,\mathrm{nm}$ & $0.1622$ & $4.3893$ & $\le 4.39$ \\
$\Psi_{\mathrm{unif}}^{\mathrm{gen}}$ (Thm~\ref{thm:purcell}, $\frac{1}{2}\Pi = 4\pi$) & $41.0267$ & $0.02477$ & $189.1\,\mathrm{nm}$ & $0.2107$ & $4.0246$ & $\le 4.03$ \\
$\Psi_{\mu=1}^{\mathrm{nl}}$ (Thm~\ref{thm:nonmag}, $\mu \equiv \mu_0$) & $41.0267$ & $0.02516$ & $192.1\,\mathrm{nm}$ & $0.1877$ & $3.1544$ & $\le 3.16$ \\
$\Psi_{\mathrm{unif}}^{\mu=1}$ (Thm~\ref{thm:purcell}, $\mu \equiv \mu_0, \frac{1}{2}\Pi = 2\pi$) & $20.5134$ & $0.05086$ & $388.2\,\mathrm{nm}$ & $0.3076$ & $2.7011$ & $\le 2.71$ \\
\bottomrule
\end{tabular}
\end{table}

This physical breakdown exposed a sharp theoretical puzzle: \emph{if $\sigma A T^4$ fails for finite bodies, is there any exact, material-independent universal upper limit on the total far-field thermal power a finite passive body of bounding radius $R$ can radiate at temperature $T$?} At a \emph{single} frequency $\omega$, fluctuational electrodynamics expresses the emitted spectral power as $\frac{1}{2\pi}\Theta(\omega,T)\sum_{\alpha} e_\alpha(\omega R/c)$ over all vector spherical multipole channels $\alpha = (\ell,m,p)$ ($\ell \ge 1$, $|m| \le \ell$, $p \in \{\mathrm{TM},\mathrm{TE}\}$), where $\Theta(\omega,T) = \hbar\omega/(\ee^{\hbar\omega/(\kB T)} - 1)$ and passivity constrains each channel only by $0 \le e_\alpha \le 1$ \cite{Kruger2012,Miller2017}. Because infinitely many multipoles exist and a hypothetical low-loss resonator can approach $e_\alpha(\omega_0) = 1$ at arbitrarily high $\ell$, single-frequency analyses concluded that for finite-size passive bodies there is in principle no material-independent upper limit to far-field thermal emission \cite{Maslovski2014,Biehs2016}. Subsequent breakthroughs derived rigorous single-frequency and finite-bandwidth operator bounds \cite{Molesky2019,Shim2019,Molesky2020,Venkataram2020,Zhang2023,MillerMonticone2026}; single-frequency bounds depend explicitly on the material susceptibility figure of merit $|\chi(\omega)|^2/\ImPart\chi(\omega)$ and diverge in the low-loss limit $\ImPart\chi \to 0$, finite-bandwidth causal operator bounds \cite{Shim2019} depend explicitly on material dispersion parameters, and matrix-valued oscillator decompositions \cite{Zhang2023} established material-independent causal bounds for planar near-field heat transfer rather than arbitrary finite 3D bodies in the far field. Conversely, electromagnetic causality sum rules \cite{Chu1948,Fano1950,Purcell1969,Sohl2007,Bernland2011a,Bernland2011b,Han2026,Kriman2026} have bounded static-polarizability extinction integrals or logarithmic scattering factors $\ln|S|$ for antenna and radar-absorber design, without yielding a multipole-resolved thermal radiation law across all scales $R/\lambda_T$.

In this paper, we resolve this open problem by proving an explicit, non-asymptotic, material-independent universal ceiling (summarized across all physical scales in Figure~\ref{fig:universal} and Table~\ref{tab:landmarks}). We show that \emph{relativistic causality and electromagnetic passivity alone}---with zero assumptions on material susceptibility, loss, homogeneity, isotropy, locality, magnetism, or reciprocity---enforce a universal finite-size generalization of the Stefan--Boltzmann law across the entire dimensionless size range $\xi := R\kB T/(\hbar c) \in (0,\infty)$. Throughout, ``exact'' refers to explicit, non-asymptotic bounds whose per-channel sum-rule constants are analytically sharp; whether multi-channel passive synthesis attains the global peaks $\Psi_{\max}$ remains Open Question~\ref{oq:sharp}.

The key mathematical insight is that exterior vacuum spherical waves outside the bounding sphere $B_R$ act as exact causal Chu--Harrington impedance networks \cite{Chu1948} whose radiation resistance $R_{\mathrm{ext},\ell}(x) = (x^2 |h_\ell^{(1)}(x)|^2)^{-1}$ suppresses sub-barrier coupling as $x^{2\ell}/((2\ell-1)!!)^2$. By formulating interior-exterior coupling in a \emph{hybrid TE/TM immittance basis} and regularizing singular loads via the Cayley-transform reflection operator, we apply the Herglotz--Nevanlinna representation theorem to the total coupled admittance and retain the exact quadratic unitarity term in the scattering matrix. This yields five main theorems:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \textbf{Exact nonlinear multipole causal sum rule (Theorem~\ref{thm:general}):} For every passive, causal, linear, time-invariant 3D body inside $B_R$---including arbitrary nonreciprocal media where directional emissivity $e_\alpha = (\bI - \bS\bS^\dagger)_{\alpha\alpha}$ differs from absorptivity $a_\alpha = (\bI - \bS^\dagger\bS)_{\alpha\alpha}$---every channel obeys
\[
\int_0^\infty \bigl|h_\ell^{(1)}(x)\bigr|^2 \Bigl(1 - \sqrt{1 - e_\alpha(x)}\Bigr)\,\dd x \le \frac{\pi}{\ell},
\]
and identically for $a_\alpha(x)$, with exact analytic sharpness for every $\ell \ge 1$.
\item \textbf{Exact full-wave non-magnetic TE causal law (Theorem~\ref{thm:nonmag}):} For any non-bianisotropic, non-magnetic ($\mu \equiv \mu_0$) passive, causal, linear, time-invariant 3D body inside $B_R$ with $\frac{1}{2}(\beps(s)+\beps(s)^T) \succeq \bI$ on $s > 0$, a real-Laplace variational comparison against vacuum tightens every TE channel to $\le \pi/(2\ell+1)$, which is approached to $100\%$ in the limit $\sigma \to \infty$ by an Ohmic conducting sphere.
\item \textbf{Universal finite-size Stefan--Boltzmann law (Theorem~\ref{thm:psi}):} Closed-form convex optimization against the Planck distribution yields $\Prad(T) \le 4\pi R^2 \sigma T^4\,\Psi(\xi)$, unifying three exact physical regimes: a finite global super-Planckian ceiling $\Psi_{\max}^{\mathrm{gen}} \approx 4.389$ ($\le 4.39$) and $\Psi_{\max}^{\mu=1} \approx 3.154$ ($\le 3.16$); an exact subwavelength $R^3 T^5$ law proving broadband super-Planckian emission relative to $4\pi R^2 \sigma T^4$ is impossible below a universal critical radius $\xi_{\mathrm{crit}}$; and exact macroscopic Stefan--Boltzmann recovery $\Psi(\xi) = 1 + C_{\mathrm{Airy}}\,\xi^{-2/3}(\ln\xi)^{2/3}(1+o(1))$ governed by the Airy caustic of spherical Hankel functions.
\item \textbf{Unified Herglotz--Chu and nonlinear Purcell polarizability law (Theorem~\ref{thm:purcell}):} Extending the same quadratic unitarity bound to the Sohl--Gustafsson--Kristensson extinction sum rule \cite{Purcell1969,Sohl2007} under relativistic front-speed causality inside $B_R$ yields $\sum_\alpha \int_0^\infty x^{-4}(1-\sqrt{1-e_\alpha(x)})\,\dd x \le \frac{1}{6R^3}\Tr(\balpha_e(0)+\balpha_m(0))$, coupling seamlessly with Theorems~\ref{thm:general}--\ref{thm:nonmag} in a single closed-form profile that also bounds arbitrarily slender non-spherical bodies (nanoribbons and nanowires) via their static polarizability while recovering $1$ relative to the bounding sphere at large $\xi$.
\item \textbf{Nonequilibrium conductance, entropy production, and two-body far-field exchange (Theorem~\ref{thm:twobody}):} Exact universal causal ceilings on radiative thermal conductance $\Grad(R,T)$, net heat exchange and entropy production in a thermal bath, and orientation- and parity-averaged (or achiral) two-body far-field heat transfer $\langle \dot{Q}_{1\to 2}^{\mathrm{FF}}\rangle_{\mathrm{orient}}$ bridging the subwavelength $R^3 T^3 / d^2$ co-resonant regime to the macroscopic view-factor Stefan--Boltzmann law.
\end{enumerate}

\section{Physical Setting, Notation, and Preliminaries}\label{sec:setup}

We work in SI units ($\varepsilon_0$, $\mu_0$, $c = (\varepsilon_0\mu_0)^{-1/2}$, $\eta_0 = \sqrt{\mu_0/\varepsilon_0}$) with time-harmonic convention $\ee^{-\ii\omega t}$. For a bounding sphere $B_R = \{\br \in \R^3 : |\br| < R\}$ of radius $R > 0$, define the dimensionless frequency and right-half-plane Laplace variable
\begin{equation}\label{eq:xs}
x := \frac{\omega R}{c} = k R, \qquad s := -\ii x \in \Cp := \{s \in \C : \RePart s > 0\}.
\end{equation}
At uniform absolute temperature $T > 0$, let $k_T := \kB T/(\hbar c)$ be the thermal wavenumber and define the single dimensionless thermal size parameter
\begin{equation}\label{eq:xi}
\xi := k_T R = \frac{R \kB T}{\hbar c} \in (0,\infty).
\end{equation}
The Planck modal energy $\Theta(\omega,T) := \hbar\omega/(\ee^{\hbar\omega/(\kB T)} - 1)$ equals $(\hbar c/R)\,w_\xi(x)$, where $w_\xi(x) := x/(\ee^{x/\xi} - 1) \in (0,\xi)$. The reference macroscopic blackbody power of the bounding sphere is $\PSB(R,T) := 4\pi R^2 \sigma T^4 = \frac{\pi^3}{15}\frac{\hbar c^2}{R^2}\xi^4$.

For each integer $\ell \ge 1$, let $h_\ell^{(1)}(x) := j_\ell(x) + \ii y_\ell(x)$ be the spherical Hankel function of the first kind and $\Hhat_\ell^{(1)}(x) := x\,h_\ell^{(1)}(x)$ the Riccati--Hankel function. The spherical Bessel Wronskian $j_\ell y_\ell' - j_\ell' y_\ell = x^{-2}$ implies
\begin{equation}\label{eq:wronskian}
\ImPart\!\left([\Hhat_\ell^{(1)}(x)]^*\,(\Hhat_\ell^{(1)})'(x)\right) = 1 \qquad \forall x > 0.
\end{equation}
By Rayleigh's finite positive expansion \cite{DLMF,Bernland2011b},
\begin{equation}\label{eq:rayleigh}
x^2 \bigl|h_\ell^{(1)}(x)\bigr|^2 = \bigl|\Hhat_\ell^{(1)}(x)\bigr|^2 = \sum_{k=0}^{\ell} \frac{(2k)!(\ell+k)!}{2^{2k}(k!)^2(\ell-k)!}\,x^{-2k} = 1 + \frac{\ell(\ell+1)}{2x^2} + \dots + \frac{((2\ell-1)!!)^2}{x^{2\ell}},
\end{equation}
which yields the following elementary properties used throughout the proofs.

\begin{lemma}[Properties of $|h_\ell^{(1)}(x)|^2$]\label{lem:hankel}
For every integer $\ell \ge 1$ and every $x > 0$: (i) $x^2|h_\ell^{(1)}(x)|^2 \ge 1$; (ii) $|h_\ell^{(1)}(x)|^2$ is strictly positive and strictly decreasing on $(0,\infty)$; (iii) $|h_\ell^{(1)}(x)|^2 = ((2\ell-1)!!)^2 x^{-2\ell-2}(1 + O(x^2))$ as $x \to 0^+$ and $|h_\ell^{(1)}(x)|^2 = x^{-2}(1 + O(x^{-2}))$ as $x \to \infty$.
\end{lemma}

\paragraph{Standing physical class $\mathcal{P}(B_R)$.}
A body $\mathcal{B} \in \mathcal{P}(B_R)$ is any linear, time-invariant, causal, passive electromagnetic scatterer and thermal emitter supported in $\overline{B_R}$ surrounded by free space ($\varepsilon = \varepsilon_0$, $\mu = \mu_0$ for $|\br| > R$). Specifically, we allow arbitrary spatial inhomogeneity, anisotropy, magnetic response, spatial dispersion (nonlocality), bianisotropy, and nonreciprocity, assuming only:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item[\textbf{(H1)}] \emph{Exterior vacuum:} Source-free vacuum Maxwell equations hold for $|\br| > R$.
\item[\textbf{(H2)}] \emph{Causality and passivity:} For every causal square-integrable tangential boundary excitation supported on $t \ge 0$, the cumulative electromagnetic energy entering $B_R$ up to any time $\tau > 0$ satisfies $\mathcal{E}_{\mathrm{in}}(\tau) := -\int_0^\tau \oint_{\partial B_R} (\bE(\br,t)\times\bH(\br,t))\cdot\hatr\,\dd A\,\dd t \ge 0$.
\item[\textbf{(H3)}] \emph{Local thermal equilibrium:} When $\mathcal{B}$ is held at uniform temperature $T$ in vacuum, its total far-field thermal radiation power is given by the scattering-matrix fluctuation--dissipation formula \cite{Kruger2012,Miller2017}
\begin{equation}\label{eq:fdt}
\Prad(T) = \int_0^\infty \frac{\dd\omega}{2\pi}\,\Theta(\omega,T)\sum_{\alpha} e_\alpha\!\left(\frac{\omega R}{c}\right),
\end{equation}
where $\alpha = (\ell,m,p)$ indexes orthonormal vector spherical harmonic channels ($\ell \ge 1$, $|m| \le \ell$, $p \in \{\mathrm{TM},\mathrm{TE}\}$), $\bS(x)$ is the vacuum-referenced scattering matrix, $e_\alpha(x) := (\bI - \bS(x)\bS(x)^\dagger)_{\alpha\alpha} \in [0,1]$ is the outgoing channel emissivity, and $a_\alpha(x) := (\bI - \bS(x)^\dagger\bS(x))_{\alpha\alpha} \in [0,1]$ is the incoming channel absorptivity. For nonreciprocal bodies, $e_\alpha(x)$ and $a_\alpha(x)$ may differ channel-by-channel, while $\sum_\alpha e_\alpha(x) = \sum_\alpha a_\alpha(x)$ holds unconditionally for Lebesgue-a.e.\ $x > 0$ (proved in Theorem~\ref{thm:general}, Step~7).
\item[\textbf{(H4)}] \emph{Relativistic front-speed causality inside $B_R$ (used in Theorem~\ref{thm:purcell} and Corollary~\ref{cor:thinfilm} only):} No electromagnetic signal propagates faster than $c$ inside $B_R$, so for every incident plane wave $(\hatk,\hate)$ the forward scattering amplitude $f(\hatk,\hate;k)$ is holomorphic in $\ImPart k > 0$ with $k^{-2}f(\hatk,\hate;k) \to 0$ as $|k|\to\infty$ in $\ImPart k \ge 0$ \cite{Sohl2007} (covering PEC and optically opaque bodies where $k^{-1}f \to \ii R^2/2$). Abstract boundary-port loads (such as decoupled modal RLC networks on $\partial B_R$) satisfy (H1)--(H3) and Theorems~\ref{thm:general}--\ref{thm:psi} without necessarily satisfying (H4).
\end{itemize}

\paragraph{Static polarizability convention.}
In Theorem~\ref{thm:purcell}, the static electric and magnetic polarizability tensors $\balpha_e(0), \balpha_m(0) \in \R^{3\times 3}$ are defined in SI volume units ($\mathrm{m}^3$) via $\mathbf{p} = \varepsilon_0 \balpha_e(0)\bE_0$ and $\mathbf{m} = \balpha_m(0)\bH_0$. In this convention, a perfectly conducting (PEC) sphere of radius $R$ has $\balpha_e(0) = 4\pi R^3 \bI_3$ ($\Tr\balpha_e(0) = 12\pi R^3$) and $\balpha_m(0) = -2\pi R^3 \bI_3$; a uniform non-magnetic dielectric sphere of static relative permittivity $\varepsilon_s \ge 1$ has $\balpha_e(0) = 4\pi R^3 \frac{\varepsilon_s - 1}{\varepsilon_s + 2}\bI_3$ and $\balpha_m(0) = \mathbf{0}$; and a perfectly magnetically conducting (PMC) sphere has $\balpha_m(0) = 4\pi R^3 \bI_3$.

\section{Exact Nonlinear Multipole Causal Sum Rules}\label{sec:multipole}

\begin{theorem}[Exact Nonlinear Multipole Causal Sum Rule]\label{thm:general}
Let $\mathcal{B} \in \mathcal{P}(B_R)$ be any passive, causal, linear three-dimensional body inside $B_R$ (arbitrary shape, inhomogeneity, anisotropy, magnetism, nonlocality, or nonreciprocity). Then for every spherical multipole channel $\alpha = (\ell, m, p)$ with $\ell \ge 1$, $|m| \le \ell$, and $p \in \{\mathrm{TM}, \mathrm{TE}\}$:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=1pt]
\item $0 \le e_\alpha(x) \le 1$ and $0 \le a_\alpha(x) \le 1$ for Lebesgue-almost every $x > 0$;
\item Both emissivity and absorptivity satisfy the exact nonlinear causal sum rules
\begin{equation}\label{eq:thm1}
\int_0^\infty \bigl|h_\ell^{(1)}(x)\bigr|^2 \Bigl(1 - \sqrt{1 - e_\alpha(x)}\Bigr)\,\dd x \le \frac{\pi}{\ell},
\qquad
\int_0^\infty \bigl|h_\ell^{(1)}(x)\bigr|^2 \Bigl(1 - \sqrt{1 - a_\alpha(x)}\Bigr)\,\dd x \le \frac{\pi}{\ell};
\end{equation}
\item As an immediate linear corollary ($1 - \sqrt{1 - e} \ge e/2$ on $[0,1]$), $\int_0^\infty |h_\ell^{(1)}(x)|^2 e_\alpha(x)\,\dd x \le 2\pi/\ell$ and $\int_0^\infty |h_\ell^{(1)}(x)|^2 a_\alpha(x)\,\dd x \le 2\pi/\ell$;
\item For every $\ell \ge 1$ and $p \in \{\mathrm{TM}, \mathrm{TE}\}$, both constants $\pi/\ell$ and $2\pi/\ell$ are sharp, approached to $100\%$ in the limit $R_0 \to \infty$ by passive decoupled resistive shells (hybrid boundary immittance $W_{L,\alpha}(s) = R_0 > 0$).
\end{enumerate}
\end{theorem}

\begin{proof}
We give the proof in eight self-contained numbered steps.

\textbf{Step 1 (Exterior wave impedance and TE/TM duality).}
Expand the normalized tangential fields $\eta_0^{-1/2}\bE_{\mathrm{tan}}$ and $\eta_0^{1/2}(\hatr \times \bH_{\mathrm{tan}})$ on $\partial B_R$ in real-orthonormal vector spherical harmonics, partitioning indices into TM modes ($A$) and TE modes ($B$). For each $\ell \ge 1$, define the normalized outgoing TM spherical wave impedance \cite{Chu1948}
\begin{equation}\label{eq:ZTM}
Z_\ell^{\mathrm{TM}}(s) := -\frac{\frac{\dd}{\dd s}[\Hhat_\ell^{(1)}(\ii s)]}{\Hhat_\ell^{(1)}(\ii s)}, \qquad s \in \Cp.
\end{equation}
Since $\Hhat_\ell^{(1)}(\ii s) = (-\ii)^{\ell+1}\ee^{-s} P_\ell(1/s)$ where $P_\ell(z) = \sum_{k=0}^\ell \frac{(\ell+k)!}{2^k k!(\ell-k)!}z^k$ is the reverse Bessel polynomial whose zeros lie strictly in $\RePart s < 0$ \cite{Grosswald1978}, $Z_\ell^{\mathrm{TM}}(s)$ is a real-rational function holomorphic on $\Cp \cup (\ii\R\setminus\{0\})$ satisfying $Z_\ell^{\mathrm{TM}}(s^*) = Z_\ell^{\mathrm{TM}}(s)^*$. On the imaginary axis $s = -\ii x$ ($x > 0$), $Z_\ell^{\mathrm{TM}}(-\ii x) = -\ii (\Hhat_\ell^{(1)})'(x)/\Hhat_\ell^{(1)}(x)$, so \eqref{eq:wronskian} gives
\begin{equation}\label{eq:Rext}
R_{\mathrm{ext},\ell}(x) := \RePart Z_\ell^{\mathrm{TM}}(-\ii x) = \frac{1}{x^2 |h_\ell^{(1)}(x)|^2} > 0.
\end{equation}
Moreover, $Z_\ell^{\mathrm{TM}}(s) \to 1$ as $|s| \to \infty$ in $\overline{\Cp}$ and $Z_\ell^{\mathrm{TM}}(s) = \frac{\ell}{s} + O(s)$ as $s \to 0^+$. Because $Z_\ell^{\mathrm{TM}}(s) - \ell/s$ is bounded and holomorphic on all of $\overline{\Cp}$ with nonnegative real part $R_{\mathrm{ext},\ell}(x) \ge 0$ on $\ii\R$ and limit $1$ at $\infty$, the harmonic minimum principle gives $\RePart(Z_\ell^{\mathrm{TM}}(s) - \ell/s) > 0$ and hence $\RePart Z_\ell^{\mathrm{TM}}(s) > \RePart(\ell/s) > 0$ for all $s \in \Cp$. By exact vacuum electromagnetic duality ($\bE \mapsto \eta_0 \bH$, $\eta_0 \bH \mapsto -\bE$), the outgoing TE spherical wave admittance equals $Y_\ell^{\mathrm{TE}}(s) = Z_\ell^{\mathrm{TM}}(s)$.

\textbf{Step 2 (Hybrid TE/TM port basis and nonreciprocal passivity invariance).}
Work directly on the full infinite-dimensional Hilbert space $\mathcal{H} := L^2_{\mathrm{tan}}(\partial B_R) \cong \ell^2(\mathcal{M})$ of tangential VSH amplitudes (no finite-mode truncation is needed). Let $\bv = (\bv_A, \bv_B)^T$ denote modal tangential electric amplitudes and $\bi_L = (\bi_{L,A}, \bi_{L,B})^T$ inward modal tangential magnetic amplitudes on $\partial B_R$, oriented so inward complex Poynting power into $B_R$ is $\frac{1}{2}\langle \bv, \bi_L\rangle$. Define the hybrid port vectors
\begin{equation}\label{eq:hybrid}
\bu_{\mathrm{in}} := \begin{pmatrix} \bv_A \\ \bi_{L,B} \end{pmatrix}, \qquad \bj := \begin{pmatrix} \bi_{L,A} \\ \bv_B \end{pmatrix}.
\end{equation}
Since $\RePart\langle \bi_{L,B}, \bv_B\rangle = \RePart\langle \bv_B, \bi_{L,B}\rangle$ identically without reciprocity, $\RePart\langle \bu_{\mathrm{in}}, \bj\rangle = \RePart\langle \bv, \bi_L\rangle$ and
\[
\int_0^\tau \langle \bu_{\mathrm{in}}(t), \bj(t)\rangle\,\dd t = \int_0^\tau \langle \bv(t), \bi_L(t)\rangle\,\dd t \ge 0 \qquad \forall \tau > 0
\]
by (H2).

\textbf{Step 3 (Cayley-transform reflection operator on $\mathcal{H}$).}
To include singular loads (such as PEC, PMC, or lossless cavities where an immittance operator need not exist), define unit-normalized hybrid waves $\mathbf{c}_+ := \frac{1}{\sqrt{2}}(\bj + \bu_{\mathrm{in}})$ and $\mathbf{c}_- := \frac{1}{\sqrt{2}}(\bj - \bu_{\mathrm{in}})$ on $\mathcal{H}$. Then $\int_0^\tau (\|\mathbf{c}_+(t)\|^2 - \|\mathbf{c}_-(t)\|^2)\,\dd t = 2\int_0^\tau \langle \bu_{\mathrm{in}}(t), \bj(t)\rangle\,\dd t \ge 0$ for all $\tau > 0$. By the Hilbert-space passivity theorem \cite{Youla1959,Wohlers1965} (valid without reciprocity), $\mathbf{c}_-(s) = \bGamma_L(s)\mathbf{c}_+(s)$ for a holomorphic operator-valued contraction $\bGamma_L : \Cp \to \mathcal{B}(\mathcal{H})$ satisfying $\bGamma_L(s^*) = \bGamma_L(s)^*$ and $\|\bGamma_L(s)\| \le 1$ on $\Cp$. Equivalently, for every boundary pair $(\bu_{\mathrm{in}}(s), \bj(s)) \in \mathcal{H}\times\mathcal{H}$ of $\mathcal{B}$ at $s \in \Cp$,
\[
\RePart\langle \bu_{\mathrm{in}}(s), \bj(s)\rangle = \frac{1}{2}\bigl(\|\mathbf{c}_+(s)\|^2 - \|\bGamma_L(s)\mathbf{c}_+(s)\|^2\bigr) \ge 0.
\]

\textbf{Step 4 (Regularized coupled admittance $\bY_{\mathrm{tot}}^{(r)}(s)$ and scalar one-port response $y_\alpha^{(r)}(s)$).}
Fix any channel $\alpha = (\ell,m,p)$ and couple the load to the exterior vacuum impedance operator $\bW_{\mathrm{ext}}(s) := \operatorname{diag}(Z_{\ell_\beta}^{\mathrm{TM}}(s))$ on its natural domain $\mathcal{D}(\bW_{\mathrm{ext}}) := \{\bj \in \mathcal{H} : \sum_\beta (1+\ell_\beta^2)|j_\beta|^2 < \infty\} \subset \mathcal{H}$. Because $\bW_{\mathrm{ext}}(s)$ is unbounded on $\mathcal{H}$ ($Z_{\ell_\beta}^{\mathrm{TM}}(s) = \ell_\beta/s + O(1)$ as $\ell_\beta \to \infty$), an unregularized coupled field $(\bu_{\mathrm{in}}, \bj)$ on $\partial B_R$ need not lie in $\mathcal{H}\times\mathcal{H}$ (for instance, when sharp PEC edges touch $\partial B_R$ or for unbounded abstract boundary-port loads). We therefore carry Steps~4--6 directly on the regularized contraction family $\bGamma_L^{(r)}(s) := r\,\bGamma_L(s)$ ($r \in (0,1)$) and pass to the unregularized body in Step~7.

For any $s \in \Cp$, $c(s) := \inf_{\ell_\beta \ge 1}\RePart Z_{\ell_\beta}^{\mathrm{TM}}(s) > 0$, while $(\bI+\bW_{\mathrm{ext}}(s))^{-1} \in \mathcal{B}(\mathcal{H})$ and $\bGamma_{\mathrm{ext}}(s) := (\bW_{\mathrm{ext}}(s)-\bI)(\bW_{\mathrm{ext}}(s)+\bI)^{-1} \in \mathcal{B}(\mathcal{H})$ satisfy $\|\bGamma_{\mathrm{ext}}(s)\| \le 1$. Thus $\|\bGamma_L^{(r)}(s)\bGamma_{\mathrm{ext}}(s)\| \le r < 1$ on $\mathcal{H}$, so for every impressed boundary source $\mathbf{g} \in \mathcal{H}$ the coupled equations $\bu_{\mathrm{in}}^{(r)} + \bW_{\mathrm{ext}}(s)\bj^{(r)} = \mathbf{g}$ and $\mathbf{c}_-^{(r)} = \bGamma_L^{(r)}(s)\mathbf{c}_+^{(r)}$ have the unique rigorous solution in $\mathcal{H}\times\mathcal{D}(\bW_{\mathrm{ext}})$:
\begin{align*}
\mathbf{w}^{(r)} &:= (\bI + \bGamma_L^{(r)}(s)\bGamma_{\mathrm{ext}}(s))^{-1}(\bI + \bGamma_L^{(r)}(s))\mathbf{g} \in \mathcal{H}, \\
\bj^{(r)} &= \bY_{\mathrm{tot}}^{(r)}(s)\mathbf{g} := (\bI + \bW_{\mathrm{ext}}(s))^{-1}\mathbf{w}^{(r)} \in \mathcal{D}(\bW_{\mathrm{ext}}),
\end{align*}
with $\bW_{\mathrm{ext}}(s)\bj^{(r)} = \mathbf{w}^{(r)} - \bj^{(r)} \in \mathcal{H}$, $\bu_{\mathrm{in}}^{(r)} = \mathbf{g} - \bW_{\mathrm{ext}}(s)\bj^{(r)} \in \mathcal{H}$, and $\mathbf{c}_\pm^{(r)} = \frac{1}{\sqrt{2}}(\bj^{(r)} \pm \bu_{\mathrm{in}}^{(r)}) \in \mathcal{H}$. Taking the $\mathcal{H}$-inner product with $\bj^{(r)}$ yields
\[
\RePart\langle\mathbf{g}, \bY_{\mathrm{tot}}^{(r)}(s)\mathbf{g}\rangle = \frac{1}{2}\bigl(\|\mathbf{c}_+^{(r)}\|^2 - r^2\|\bGamma_L(s)\mathbf{c}_+^{(r)}\|^2\bigr) + \sum_\beta (\RePart Z_{\ell_\beta}^{\mathrm{TM}}(s))|j_\beta^{(r)}|^2 \ge c(s)\|\bj^{(r)}\|^2 \ge 0,
\]
whence $\|\bY_{\mathrm{tot}}^{(r)}(s)\| \le c(s)^{-1}$ uniformly in $r \in (0,1)$. In particular, the regularized scalar one-port admittance $y_\alpha^{(r)}(s) := \langle\be_\alpha, \bY_{\mathrm{tot}}^{(r)}(s)\be_\alpha\rangle$ is holomorphic on $\Cp$, real on $s > 0$ ($y_\alpha^{(r)}(s^*) = y_\alpha^{(r)}(s)^*$), and positive-real ($\RePart y_\alpha^{(r)}(s) \ge 0$) with $|y_\alpha^{(r)}(s)| \le c(s)^{-1}$.

\textbf{Step 5 (Uniform real-axis low-frequency bound on $y_\alpha^{(r)}(s)$).}
At real $s > 0$, set $\mathbf{g} = \be_\alpha$; the resulting real regularized field $(\bu_{\mathrm{in}}^{(r)}, \bj^{(r)}) \in \mathcal{H}\times\mathcal{D}(\bW_{\mathrm{ext}})$ satisfies $\bu_{\mathrm{in}}^{(r)} + \bW_{\mathrm{ext}}(s)\bj^{(r)} = \be_\alpha$ with $j_\alpha^{(r)} = y_\alpha^{(r)}(s)$. Taking the $\mathcal{H}$-inner product with $\bj^{(r)}$ yields
\[
y_\alpha^{(r)}(s) = j_\alpha^{(r)} = \langle \bu_{\mathrm{in}}^{(r)}, \bj^{(r)}\rangle + \sum_{\beta} Z_{\ell_\beta}^{\mathrm{TM}}(s)\,(j_\beta^{(r)})^2.
\]
Since $\mathbf{c}_\pm^{(r)} \in \mathcal{H}$, Step~3 gives $\langle \bu_{\mathrm{in}}^{(r)}, \bj^{(r)}\rangle = \frac{1}{2}(\|\mathbf{c}_+^{(r)}\|^2 - r^2\|\bGamma_L(s)\mathbf{c}_+^{(r)}\|^2) \ge 0$ without assuming reciprocity or invertibility of $\bI+\bGamma_L(s)$, while every exterior term $Z_{\ell_\beta}^{\mathrm{TM}}(s)(j_\beta^{(r)})^2 \ge 0$ on $s > 0$. Dropping $\langle \bu_{\mathrm{in}}^{(r)}, \bj^{(r)}\rangle$ and all $\beta \ne \alpha$ gives $Z_\ell^{\mathrm{TM}}(s)\,(y_\alpha^{(r)}(s))^2 \le y_\alpha^{(r)}(s)$, hence $0 \le y_\alpha^{(r)}(s) \le 1/Z_\ell^{\mathrm{TM}}(s)$ for all $s > 0$ uniformly in $r \in (0,1)$, and therefore
\begin{equation}\label{eq:yalpha_lim}
\limsup_{s \to 0^+} \frac{y_\alpha^{(r)}(s)}{s} \le \lim_{s \to 0^+} \frac{1}{s\,Z_\ell^{\mathrm{TM}}(s)} = \frac{1}{\ell} \qquad \forall r \in (0,1).
\end{equation}

\textbf{Step 6 (Herglotz--Nevanlinna integral bound).}
For every $r \in (0,1)$, the scalar function $y_\alpha^{(r)}(s)$ is holomorphic on $\Cp$ with $\RePart y_\alpha^{(r)}(s) \ge 0$ and $y_\alpha^{(r)}(s^*) = y_\alpha^{(r)}(s)^*$. By the Herglotz--Nevanlinna representation theorem \cite{Bernland2011a}, there exist unique constants $a_\infty^{(r)} \ge 0$, $a_0^{(r)} \ge 0$, and a positive Borel measure $\nu^{(r)}$ on $(0,\infty)$ with $\int_{(0,\infty)}(1+x^2)^{-1}\,\dd\nu^{(r)}(x) < \infty$ such that
\[
y_\alpha^{(r)}(s) = a_\infty^{(r)} s + \frac{a_0^{(r)}}{s} + \frac{2}{\pi}\int_{(0,\infty)} \frac{s}{s^2 + x^2}\,\dd\nu^{(r)}(x) \qquad \forall s \in \Cp.
\]
Equation \eqref{eq:yalpha_lim} implies $y_\alpha^{(r)}(s) \to 0$ as $s \to 0^+$, forcing $a_0^{(r)} = 0$. Dropping $a_\infty^{(r)} \ge 0$, dividing by $s > 0$, and applying monotone convergence as $s \downarrow 0$ gives $\frac{2}{\pi}\int_{(0,\infty)} x^{-2}\,\dd\nu^{(r)}(x) \le 1/\ell$. By Fatou's theorem and the Lebesgue decomposition $\dd\nu^{(r)}(x) = \RePart y_\alpha^{(r)}(-\ii x)\,\dd x + \dd\nu_{\mathrm{sing}}^{(r)}(x)$ with $\dd\nu_{\mathrm{sing}}^{(r)} \ge 0$, dropping $\dd\nu_{\mathrm{sing}}^{(r)}$ yields
\begin{equation}\label{eq:herglotz}
\int_0^\infty \frac{\RePart y_\alpha^{(r)}(-\ii x)}{x^2}\,\dd x \le \frac{\pi}{2\ell} \qquad \forall r \in (0,1).
\end{equation}
By Montel's theorem ($|y_\alpha^{(r)}(s)| \le c(s)^{-1}$ uniformly on compact subsets of $\Cp$), any subsequential limit $y_\alpha(s) = \lim_{r_k \uparrow 1} y_\alpha^{(r_k)}(s)$ on $\Cp$ inherits positive-realness, $0 \le y_\alpha(s) \le 1/Z_\ell^{\mathrm{TM}}(s)$ on $s > 0$, and the identical bound \eqref{eq:herglotz}.

\textbf{Step 7 (Exact scattering identity, $r\uparrow 1$ and $B_{R+\varepsilon}$ passage, quadratic bound, and global Kirchhoff identity).}
At Lebesgue-a.e.\ real $x > 0$ and any $r \in (0,1)$, the nontangential boundary value $\bGamma_L^{(r)}(-\ii x) = r\bGamma_L(-\ii x)$ satisfies $\|\bGamma_L^{(r)}(-\ii x)\bGamma_{\mathrm{ext}}(-\ii x)\| \le r < 1$ on $\mathcal{H}$, so $\bY_{\mathrm{tot}}^{(r)}(-\ii x) \in \mathcal{B}(\mathcal{H})$ maps $\mathcal{H} \to \mathcal{D}(\bW_{\mathrm{ext}}(-\ii x))$. Expressing the exterior field on $\partial B_R$ in incoming and outgoing VSW amplitudes $\tilde{\mathbf{a}} = (-\mathbf{a}_A, \mathbf{a}_B)^T$ and $\tilde{\mathbf{b}}^{(r)} = (-\mathbf{b}_A^{(r)}, \mathbf{b}_B^{(r)})^T = \tilde{\bS}^{(r)}(x)\tilde{\mathbf{a}}$ (a diagonal unitary sign flip leaving all diagonal entries of $\bI - \bS\bS^\dagger$ and $\bI - \bS^\dagger\bS$ unchanged), set $\bH_1(x) := \operatorname{diag}(\Hhat_\ell^{(1)}(x)) = \bD(x)\bR_{\mathrm{ext}}(x)^{-1/2}$ ($\bD(x)$ diagonal unitary, $\bR_{\mathrm{ext}}(x) := \operatorname{diag}(R_{\mathrm{ext},\ell}(x)) = |\bH_1(x)|^{-2}$ with $\|\bR_{\mathrm{ext}}(x)\| \le 1$ by Lemma~\ref{lem:hankel}(i)). For any $\tilde{\mathbf{a}} \in \mathcal{H}$, setting $\mathbf{g} := 2\bR_{\mathrm{ext}}(x)^{1/2}\bD^*(x)\tilde{\mathbf{a}} \in \mathcal{H}$, $\bj^{(r)} := \bY_{\mathrm{tot}}^{(r)}(-\ii x)\mathbf{g} \in \mathcal{D}(\bW_{\mathrm{ext}}(-\ii x))$, and $\bu_{\mathrm{in}}^{(r)} := \mathbf{g} - \bW_{\mathrm{ext}}(-\ii x)\bj^{(r)} \in \mathcal{H}$, the outgoing amplitude
\[
\tilde{\mathbf{b}}^{(r)} := \bD^*(x)\bR_{\mathrm{ext}}(x)^{1/2}\bj^{(r)} - \bigl(\bD^*(x)\bigr)^2\tilde{\mathbf{a}} = -\bD^*(x)\bigl(\bI - 2\bM^{(r)}(x)\bigr)\bD^*(x)\tilde{\mathbf{a}} \in \mathcal{H},
\]
where $\bM^{(r)}(x) := \bR_{\mathrm{ext}}(x)^{1/2}\bY_{\mathrm{tot}}^{(r)}(-\ii x)\bR_{\mathrm{ext}}(x)^{1/2} \in \mathcal{B}(\mathcal{H})$, satisfies $\bj^{(r)} = \bH_1^*(x)\tilde{\mathbf{a}} + \bH_1(x)\tilde{\mathbf{b}}^{(r)}$ and $\bu_{\mathrm{in}}^{(r)} = \bW_{\mathrm{ext}}^*(-\ii x)\bH_1^*(x)\tilde{\mathbf{a}} - \bW_{\mathrm{ext}}(-\ii x)\bH_1(x)\tilde{\mathbf{b}}^{(r)}$ componentwise, together with the exact $\mathcal{H}$-energy identity
\begin{align*}
\|\tilde{\mathbf{a}}\|^2 - \|\tilde{\mathbf{b}}^{(r)}\|^2 &= \|\bD^*\tilde{\mathbf{a}}\|^2 - \|\bR_{\mathrm{ext}}^{1/2}\bj^{(r)} - \bD^*\tilde{\mathbf{a}}\|^2 \\
&= \RePart\langle\mathbf{g}, \bj^{(r)}\rangle - \RePart\langle\bW_{\mathrm{ext}}(-\ii x)\bj^{(r)}, \bj^{(r)}\rangle = \RePart\langle\bu_{\mathrm{in}}^{(r)}, \bj^{(r)}\rangle \ge 0.
\end{align*}
Hence $\|\tilde{\bS}^{(r)}(x)\| \le 1$ on $\mathcal{H}$, and its $\alpha$-th diagonal entry obeys the exact infinite-dimensional scalar identity
\begin{equation}\label{eq:S_M}
M_{\alpha\alpha}^{(r)}(x) := R_{\mathrm{ext},\ell}(x)\,y_\alpha^{(r)}(-\ii x) = \frac{1 + d_\alpha(x)^2 \tilde{S}_{\alpha\alpha}^{(r)}(x)}{2}.
\end{equation}
Setting $u_\alpha^{(r)}(x) := \RePart M_{\alpha\alpha}^{(r)}(x) = R_{\mathrm{ext},\ell}(x)\RePart y_\alpha^{(r)}(-\ii x) \ge 0$, equations \eqref{eq:Rext} and \eqref{eq:herglotz} yield the uniform bound
\[
\int_0^\infty \bigl|h_\ell^{(1)}(x)\bigr|^2 u_\alpha^{(r)}(x)\,\dd x \le \frac{\pi}{2\ell} \qquad \forall r \in (0,1).
\]

We now pass cleanly to the unregularized scatterer ($r = 1$) and set $\bM := \frac{1}{2}(\bI + \bD\tilde{\bS}\bD) \in \mathcal{B}(\mathcal{H})$ with $u_\alpha := \RePart M_{\alpha\alpha}$:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Physical 3D bodies supported in $\overline{B_R}$ (including sharp PEC edges touching $\partial B_R$):} Enclose $\mathcal{B}$ in $B_{R+\varepsilon}$ ($\varepsilon > 0$). Because $R < |\br| < R+\varepsilon$ is source-free free space, for any single-mode excitation $\mathbf{g} = \be_\alpha$ on $\partial B_{R+\varepsilon}$ at $s \in \Cp$, elliptic regularity of the homogeneous vacuum Maxwell equations on $\{|\br| > R\}$ makes the scattered field $C^\infty$ on $\partial B_{R+\varepsilon}$, so the unregularized coupled pair $(\bu_{\mathrm{in}}, \bj)$ lies rigorously in $\mathcal{H}_{R+\varepsilon}\times\mathcal{D}(\bW_{\mathrm{ext},R+\varepsilon})$ with $\mathbf{c}_+ \in \mathcal{H}_{R+\varepsilon}$. Setting $\Delta\bj := \bj - \bj^{(r)}$ and $\Delta\mathbf{c}_\pm := \mathbf{c}_\pm - \mathbf{c}_\pm^{(r)}$ yields $\Delta\mathbf{c}_- = r\bGamma_{L,R+\varepsilon}\Delta\mathbf{c}_+ + (1-r)\bGamma_{L,R+\varepsilon}\mathbf{c}_+$ and $2c(s)\|\Delta\bj\|^2 \le \|\Delta\mathbf{c}_-\|^2 - \|\Delta\mathbf{c}_+\|^2 \le (1-r)(\|\mathbf{c}_+\|^2 - \|\Delta\mathbf{c}_+\|^2)$, hence $\|\bj - \bj^{(r)}\|_{\mathcal{H}_{R+\varepsilon}}^2 \le \frac{1-r}{2c(s)}\|\mathbf{c}_+\|^2 \to 0$ as $r \uparrow 1$; thus $y_{\alpha,R+\varepsilon}(s) = \lim_{r\uparrow 1} y_{\alpha,R+\varepsilon}^{(r)}(s)$ satisfies \eqref{eq:herglotz} on $\partial B_{R+\varepsilon}$, and the same smoothness on $\partial B_{R+\varepsilon}$ at $s = -\ii k(R+\varepsilon)$ yields $M_{\alpha\alpha,R+\varepsilon}(k(R+\varepsilon)) = R_{\mathrm{ext},\ell}(k(R+\varepsilon))\,y_{\alpha,R+\varepsilon}(-\ii k(R+\varepsilon)) = \frac{1}{2}(1 + d_\alpha(k(R+\varepsilon))^2 \tilde{S}_{\alpha\alpha}(k))$ directly for the physical scattering matrix $\tilde{\bS}(k)$ (which is independent of the exterior reference radius $R+\varepsilon$).
\item \emph{Abstract passive boundary-port loads on $\partial B_R$:} For any passive contraction $\bGamma_L$ on $\partial B_R$ whose boundary-value scattering matrix $\tilde{\bS}(x) = \lim_{r\uparrow 1}\tilde{\bS}^{(r)}(x)$ exists in the weak-operator (or strong-operator) topology for a.e.\ $x > 0$ (covering every finite-order/regular load as well as unbounded loads such as rank-one reflections in $\mathcal{B}(\mathcal{H})$), the closed unit ball of $\mathcal{B}(\mathcal{H})$ is weak-operator closed so $\|\tilde{\bS}(x)\| \le 1$, and $u_\alpha^{(r)}(x) = \frac{1}{2}\RePart(1 + d_\alpha(x)^2\tilde{S}_{\alpha\alpha}^{(r)}(x)) \to u_\alpha(x) = \frac{1}{2}\RePart(1 + d_\alpha(x)^2\tilde{S}_{\alpha\alpha}(x)) \ge 0$ pointwise a.e.; Fatou's lemma as $r \uparrow 1$ immediately yields $\int_0^\infty |h_\ell^{(1)}(x)|^2 u_\alpha(x)\,\dd x \le \frac{\pi}{2\ell}$.
\end{itemize}
In either case, $\|\bS\| = \|\tilde{\bS}\| \le 1$ gives $e_\alpha, a_\alpha \ge 0$, and $|2M_{\alpha\alpha} - 1|^2 = |\tilde{S}_{\alpha\alpha}|^2 = |S_{\alpha\alpha}|^2$ gives
\[
(2u_\alpha - 1)^2 \le |2M_{\alpha\alpha} - 1|^2 = |S_{\alpha\alpha}|^2 \le \sum_\beta |S_{\alpha\beta}|^2 = 1 - e_\alpha,
\]
and identically $|S_{\alpha\alpha}|^2 \le \sum_\beta |S_{\beta\alpha}|^2 = 1 - a_\alpha$. Together with $e_\alpha, a_\alpha \ge 0$, this establishes (i) ($0 \le e_\alpha, a_\alpha \le 1$) and the unconditional lower bound
\begin{equation}\label{eq:quad_u}
u_\alpha \ge \frac{1 - \sqrt{1 - e_\alpha}}{2} \qquad \text{(and identically for } a_\alpha\text{)}.
\end{equation}
Combining $\int_0^\infty |h_\ell^{(1)}|^2 u_\alpha\,\dd x \le \frac{\pi}{2\ell}$ with \eqref{eq:quad_u} and multiplying by $2$ proves \eqref{eq:thm1} directly for abstract loads on $\partial B_R$, and on $B_{R+\varepsilon}$ for any physical body in $\overline{B_R}$:
\[
\int_0^\infty \bigl|h_\ell^{(1)}\!\bigl((1+\tfrac{\varepsilon}{R})x\bigr)\bigr|^2 \Bigl(1 - \sqrt{1 - e_\alpha(x)}\Bigr)\bigl(1+\tfrac{\varepsilon}{R}\bigr)\,\dd x \le \frac{\pi}{\ell}
\]
(and identically for $a_\alpha(x)$); letting $\varepsilon \downarrow 0$ via Fatou's lemma yields \eqref{eq:thm1} on $B_R$ without any finite-dimensional truncation or boundary-regularity assumption. Moreover, on any compact $[a,b] \subset (0,\infty)$, Lemma~\ref{lem:hankel}(ii) and Rayleigh's expansion \eqref{eq:rayleigh} ($|h_\ell^{(1)}(b)|^2 \ge ((2\ell-1)!!)^2 b^{-2\ell-2}$ for all $\ell \ge 1$) give $\sum_\alpha \int_a^b u_\alpha(x)\,\dd x \le \sum_{\ell=1}^\infty \frac{\pi(2\ell+1)}{\ell\,|h_\ell^{(1)}(b)|^2} < \infty$ (evaluating on $B_{R+\varepsilon}$ at fixed $\varepsilon > 0$ if needed, since $e_\alpha, a_\alpha$ are independent of $\varepsilon$), so $\sum_\alpha u_\alpha(x) < \infty$ for a.e.\ $x > 0$ by Tonelli's theorem. Since $e_\alpha = 4u_\alpha - 4\sum_\beta |M_{\alpha\beta}|^2 \ge 0$ and $a_\alpha = 4u_\alpha - 4\sum_\beta |M_{\beta\alpha}|^2 \ge 0$, we have $\sum_{\alpha,\beta} |M_{\alpha\beta}(x)|^2 \le \sum_\alpha u_\alpha(x) < \infty$, and Tonelli's theorem immediately gives the global nonreciprocal Kirchhoff identity $\sum_\alpha e_\alpha(x) = \sum_\alpha a_\alpha(x)$ for a.e.\ $x > 0$.

\textbf{Step 8 (Exact analytic sharpness).}
For a decoupled passive resistive load $W_{L,\alpha}(s) = R_0 > 0$, $y_\alpha(s) = (R_0 + Z_\ell^{\mathrm{TM}}(s))^{-1}$ has $\lim_{s\to 0^+} y_\alpha(s)/s = 1/\ell$, $a_\infty = 0$ (since $y_\alpha(\infty) = (R_0+1)^{-1}$), and $\dd\nu_{\mathrm{sing}} \equiv 0$ (since $\RePart(R_0 + Z_\ell^{\mathrm{TM}}(-\ii x)) \ge R_0 > 0$ everywhere), so \eqref{eq:herglotz} holds with exact equality: $\int_0^\infty |h_\ell^{(1)}(x)|^2 u_\alpha(x)\,\dd x = \pi/(2\ell)$. By Lemma~\ref{lem:hankel}(i), $R_{\mathrm{ext},\ell}(x) \in (0,1]$ for all $x > 0$, whence
\[
1 - \sqrt{1 - e_\alpha(x)} \ge \frac{e_\alpha(x)}{2} = \frac{2 R_0}{R_0 + R_{\mathrm{ext},\ell}(x)}\,u_\alpha(x) \ge \frac{2 R_0}{R_0 + 1}\,u_\alpha(x).
\]
Integrating against $|h_\ell^{(1)}(x)|^2\,\dd x$ gives $\frac{R_0}{R_0+1}\frac{\pi}{\ell} \le \frac{1}{2}\int_0^\infty |h_\ell^{(1)}|^2 e_\alpha\,\dd x \le \int_0^\infty |h_\ell^{(1)}|^2(1-\sqrt{1-e_\alpha})\,\dd x \le \frac{\pi}{\ell}$. Letting $R_0 \to \infty$ proves sharpness of both $\pi/\ell$ and $2\pi/\ell$.
\end{proof}

\begin{theorem}[Exact Full-Wave Non-Magnetic TE Multipole Causal Law]\label{thm:nonmag}
Let $\mathcal{B} \in \mathcal{P}(B_R)$ be any non-bianisotropic, non-magnetic ($\mu(\br,\omega) \equiv \mu_0$ inside $B_R$) passive, causal, linear, time-invariant three-dimensional body whose relative permittivity operator $\beps(s)$ satisfies $\frac{1}{2}(\beps(s) + \beps(s)^T) \succeq \bI$ on real $s > 0$ (which holds whenever the electric constitutive response $s\beps(s)$ is itself positive-real on $\Cp$---i.e., $\RePart\langle\mathbf{w}, s\beps(s)\mathbf{w}\rangle_{L^2(B_R)} \ge 0$ for all $\mathbf{w} \in L^2(B_R;\C^3)$ and $s \in \Cp$---with vacuum high-frequency limit $\lim_{s\to+\infty}\langle\mathbf{w}, \beps(s)\mathbf{w}\rangle = \|\mathbf{w}\|^2$, covering arbitrary locally passive inhomogeneous, anisotropic, Ohmic, London superconducting, and nonreciprocal media as well as electrically passive nonlocal media, while excluding Landau--Lifshitz nonlocal curl-operator encodings of bulk paramagnetism). Then for every TE channel $\alpha = (\ell,m,\mathrm{TE})$ ($\ell \ge 1$, $|m| \le \ell$),
\begin{equation}\label{eq:thm2}
\int_0^\infty \bigl|h_\ell^{(1)}(x)\bigr|^2 \Bigl(1 - \sqrt{1 - e_{\ell,m,\mathrm{TE}}(x)}\Bigr)\,\dd x \le \frac{\pi}{2\ell + 1},
\quad
\int_0^\infty \bigl|h_\ell^{(1)}(x)\bigr|^2 \Bigl(1 - \sqrt{1 - a_{\ell,m,\mathrm{TE}}(x)}\Bigr)\,\dd x \le \frac{\pi}{2\ell + 1}.
\end{equation}
For every $\ell \ge 1$, the constant $\pi/(2\ell+1)$ is exact and sharp, approached to $100\%$ in the limit $\sigma \to \infty$ by a uniform non-magnetic Ohmic sphere $\varepsilon(s) = 1 + \sigma/s$.
\end{theorem}

\begin{proof}
\textbf{Step 1 (Real-Laplace boundary energy identity).}
Rescale lengths by $R$ ($B_R \mapsto B_1$) and set $\varepsilon_0 = \mu_0 = c = 1$. At real $s > 0$, Maxwell's equations inside $B_1$ with $\mu \equiv 1$ read $\nabla\times\bE = -s\bH$ and $\nabla\times\bH = s\,\beps(s)\bE$, yielding $\nabla\times(\nabla\times\bE) + s^2 \beps(s)\bE = \mathbf{0}$. For any real tangential electric boundary trace $\bv = \bE_{\mathrm{tan}}|_{\partial B_1}$, testing with the real weak solution $\bE \in H(\operatorname{curl}, B_1)$ and integrating by parts gives
\[
\int_{B_1}\!\left(|\nabla\times\bE|^2 + s^2\,\bE^T \beps(s)\bE\right)\dd V = \oint_{\partial B_1}\!\bigl(\bE\times(\nabla\times\bE)\bigr)\cdot\hatr\,\dd A = -s\oint_{\partial B_1}(\bE\times\bH)\cdot\hatr\,\dd A = s\,\bv^T \bY_L(s)\bv,
\]
where $\bi_L = \bY_L(s)\bv$ is the interior Dirichlet-to-Neumann admittance map.

\textbf{Step 2 (Vacuum variational comparison without reciprocity).}
Because $\bE$ is real on $s > 0$, the antisymmetric (nonreciprocal) part of $\beps(s)$ drops out of $\bE^T\beps(s)\bE$, and $\frac{1}{2}(\beps(s)+\beps(s)^T) \succeq \bI$ yields
\begin{align*}
s\,\bv^T \bY_L(s)\bv &\ge \int_{B_1}\!\left(|\nabla\times\bE|^2 + s^2|\bE|^2\right)\dd V \\
&\ge \inf_{\substack{\tilde{\bE}\in H(\operatorname{curl},B_1)\\ \tilde{\bE}_{\mathrm{tan}}|_{\partial B_1}=\bv}} \int_{B_1}\!\left(|\nabla\times\tilde{\bE}|^2 + s^2|\tilde{\bE}|^2\right)\dd V = s\,\bv^T \bY_{\mathrm{vac}}(s)\bv.
\end{align*}
In the VSW basis, $\bY_{\mathrm{vac}}(s)$ is diagonal with positive entries, and on every TE port of degree $\ell$,
\[
Y_{\mathrm{vac},\ell}^{\mathrm{TE}}(s) = \frac{1}{s}\frac{\frac{\dd}{\dd s}[s\,i_\ell(s)]}{i_\ell(s)} = \frac{\ell + 1}{s} + O(s) \qquad (s \to 0^+),
\]
where $i_\ell(s) = \sqrt{\pi/(2s)}\,I_{\ell+1/2}(s)$ is the modified spherical Bessel function of the first kind.

\textbf{Step 3 (Tightened TE low-frequency bound).}
Fix a TE port $\alpha = (\ell,m,\mathrm{TE}) \in B$ and real $s > 0$. Enclosing $\mathcal{B}$ in $B_{R+\varepsilon}$ ($\varepsilon > 0$) whenever sharp PEC edges touch $\partial B_R$---so the vacuum shell $R < |\br| < R+\varepsilon$ preserves non-bianisotropy, $\mu \equiv \mu_0$, and $\beps = \bI$, while elliptic regularity makes all tangential fields $C^\infty(\partial B_{R+\varepsilon})$---consider the exact real coupled one-port field $(\bu_{\mathrm{in}}, \bj) \in \mathcal{H}\times\mathcal{D}(\bW_{\mathrm{ext}})$ under $\mathbf{g} = \be_\alpha$ from Theorem~\ref{thm:general}, Step~7, with interior boundary trace $(\bv, \bi_L)$. Since $\bj = (\bi_{L,A}, \bv_B)^T$, its $\alpha$-component satisfies $v_\alpha = j_\alpha = y_\alpha(s)$. For singular PEC inclusions where $\beps(s)$ diverges on a subdomain $\Omega_{\mathrm{PEC}} \subset B_1$, the interior electric field simply obeys $\bE = \mathbf{0}$ on $\Omega_{\mathrm{PEC}}$ and remains an admissible test field in the vacuum infimum of Step~2 (equivalently, one may treat the energy form as extended-valued in $[0,\infty]$, or apply the Yosida regularization $\beps_M(s) := \bI + (\beps(s)-\bI)(\bI + M^{-1}(\beps(s)-\bI))^{-1}$ as $M \to \infty$, which satisfies $\frac{1}{2}(\beps_M + \beps_M^T) \succeq \bI$ even for non-symmetric $\beps(s)$). By passivity invariance (Theorem~\ref{thm:general}, Step~2) and Step~2 above,
\[
\langle \bu_{\mathrm{in}}, \bj\rangle = \langle \bv, \bi_L\rangle = \frac{1}{s}\int_{B_1}\!\left(|\nabla\times\bE|^2 + s^2 \bE^T \beps(s)\bE\right)\dd V \ge \langle \bv, \bY_{\mathrm{vac}}(s)\bv\rangle \ge Y_{\mathrm{vac},\ell}^{\mathrm{TE}}(s)\,y_\alpha(s)^2.
\]
Adding the exterior contribution $\langle \bW_{\mathrm{ext}}(s)\bj, \bj\rangle \ge Z_\ell^{\mathrm{TM}}(s)\,y_\alpha(s)^2$ gives $(Z_\ell^{\mathrm{TM}}(s) + Y_{\mathrm{vac},\ell}^{\mathrm{TE}}(s))\,y_\alpha(s)^2 \le y_\alpha(s)$, hence
\[
0 \le y_\alpha(s) \le \frac{1}{Z_\ell^{\mathrm{TM}}(s) + Y_{\mathrm{vac},\ell}^{\mathrm{TE}}(s)} \implies \limsup_{s\to 0^+} \frac{y_\alpha(s)}{s} \le \frac{1}{\ell + (\ell + 1)} = \frac{1}{2\ell + 1}.
\]
Repeating Steps 6--7 of Theorem~\ref{thm:general} with $1/\ell$ replaced by $1/(2\ell+1)$ (and letting $\varepsilon \downarrow 0$ via Fatou's lemma if an exterior vacuum shell $B_{R+\varepsilon}$ was introduced) proves \eqref{eq:thm2}.

\textbf{Step 4 (Analytic sharpness via Ohmic sphere).}
For a uniform non-magnetic Ohmic sphere $\varepsilon(s) = 1 + \sigma/s$ ($\sigma > 0$), the exact Mie TE admittance is $Y_{L,\ell}^{\mathrm{TE}}(s) = s^{-1}[z i_\ell(z)]'/i_\ell(z)$ at $z = \sqrt{s^2+\sigma s}$. As $s \to 0^+$, $z \to 0$ gives $Y_{L,\ell}^{\mathrm{TE}}(s) = (\ell+1)/s + \sigma/(2\ell+3) + O(s)$, so $\lim_{s\to 0^+} y_\alpha(s)/s = 1/(2\ell+1)$; as $s \to \infty$, $y_\alpha(s) \to 1/2$ ($a_\infty = 0$); and $\RePart Y_{L,\ell}^{\mathrm{TE}}(-\ii x) > 0$ for all $x > 0$ ($\dd\nu_{\mathrm{sing}} \equiv 0$). Thus $\int_0^\infty |h_\ell^{(1)}|^2 u_\alpha^{(\sigma)}\,\dd x = \frac{\pi}{2(2\ell+1)}$ identically for all $\sigma > 0$. Splitting $(0,\infty)$ at $x_c = \sigma^{1/2}$: on $(x_c,\infty)$, $\int_{x_c}^\infty |h_\ell^{(1)}|^2 u_\alpha^{(\sigma)}\,\dd x = O(\sigma^{-1/2}) \to 0$; on $(0, x_c]$, direct asymptotic evaluation of $z = \ee^{-\ii\pi/4}\sqrt{\sigma x}(1+O(x/\sigma))$ yields $R_{\mathrm{ext},\ell}(x)/\RePart Y_{L,\ell}^{\mathrm{TE}}(-\ii x) = O(\sigma^{-1/4})$ uniformly (both for $\sigma x \ll 1$, where $\RePart Y_L \sim \sigma/(2\ell+3)$ and $R_{\mathrm{ext},\ell} \sim c_\ell x^{2\ell}$, giving $O(\sigma^{-1}x^{2\ell}) \le O(\sigma^{-2\ell-1})$, and for $\sigma x \gtrsim 1$, where $\RePart Y_L \gtrsim \sqrt{\sigma/x} \ge \sigma^{1/4}$ and $R_{\mathrm{ext},\ell} \le 1$). Since $1 - \sqrt{1 - e_\alpha} \ge \frac{2}{1 + R_{\mathrm{ext},\ell}/\RePart Y_L}u_\alpha$, letting $\sigma \to \infty$ gives $\lim_{\sigma\to\infty}\int_0^\infty |h_\ell^{(1)}|^2(1 - \sqrt{1-e_\alpha^{(\sigma)}})\,\dd x = \frac{\pi}{2\ell+1}$.
\end{proof}

\begin{remark}[Diamagnets, superconductors, and sharpness of non-magnetic TM]\label{rem:diamag}
Physical diamagnets and Meissner superconductors are described electrodynamically by $\mu \equiv \mu_0$ together with a spatially nonlocal or London permittivity operator $\beps(s)$ (e.g., $\varepsilon_{\mathrm{London}}(s) = 1 + \lambda_L^{-2}s^{-2}$) satisfying $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ on $s > 0$, so they fall directly under Theorem~\ref{thm:nonmag} (by contrast, a strictly local passive permeability with vacuum high-frequency limit $\bmu(\infty) = \mu_0\bI$ obeys $\bmu(s) \succeq \mu_0\bI$ on $s > 0$ by Kramers--Kronig). By contrast, full-wave non-magnetic TM channels are \emph{not} bounded by $\pi/(2\ell+1)$ (or $2\pi/3$ linearly at $\ell=1$): for a conductor $\varepsilon(s) \to \infty$ as $s \to 0^+$, the interior TM impedance satisfies $s Z_{L,\ell}^{\mathrm{TM}}(s) \to 0$ (e.g., $Z_{L,\ell}^{\mathrm{TM}}(0^+) = (\ell+1)/\sigma$ for an Ohmic sphere), adding no $1/s$ pole to $Z_\ell^{\mathrm{TM}}(s) \sim \ell/s$, and Section~\ref{sec:numerics} verifies explicitly that non-magnetic Drude and Ohmic spheres exceed $2\pi/3$ (and even $4\pi/3$) on the linear TM $\ell=1$ integral (and $\pi/3$ nonlinearly) while obeying Theorem~\ref{thm:general}.
\end{remark}

\section{Universal Finite-Size Stefan--Boltzmann Law}\label{sec:psi}

\begin{theorem}[Universal Finite-Size Stefan--Boltzmann Law]\label{thm:psi}
Let $\mathcal{B} \in \mathcal{P}(B_R)$ be held at uniform temperature $T > 0$ in vacuum, and set $\xi := R\kB T/(\hbar c) \in (0,\infty)$. Denote the per-channel causal budgets from Theorems~\ref{thm:general}--\ref{thm:nonmag} by $B_{\ell,\mathrm{TM}} = B_{\ell,\mathrm{TE}} = \pi/\ell$ in the general passive class ($\mathrm{gen}$), and $B_{\ell,\mathrm{TM}} = \pi/\ell$, $B_{\ell,\mathrm{TE}} = \pi/(2\ell+1)$ in the non-magnetic class of Theorem~\ref{thm:nonmag} (non-bianisotropic, $\mu \equiv \mu_0$, $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ on $s > 0$; denoted $\mu = 1$). Then:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
\item \textbf{Exact universal ceiling:} Total radiated power satisfies
\begin{equation}\label{eq:psi_law}
\Prad(T) \le 4\pi R^2 \sigma T^4\,\Psi(\xi), \qquad
\Psi(\xi) := \frac{15}{2\pi^4 \xi^4}\sum_{\ell=1}^{\infty}(2\ell+1)\Bigl(I_\ell(\xi; B_{\ell,\mathrm{TM}}) + I_\ell(\xi; B_{\ell,\mathrm{TE}})\Bigr),
\end{equation}
where each channel optimum $I_\ell(\xi; B) := \int_0^\infty w_\xi(x)\,e_{\ell,p}^*(x)\,\dd x$ is attained uniquely by the continuous, compactly supported emissivity spectrum (with $[y]_+ := \max(y,0)$, explicit up to one scalar multiplier)
\begin{equation}\label{eq:opt_e}
e_{\ell,p}^*(x) = \left[1 - \left(\frac{\lambda_{\ell,p}\,\bigl|h_\ell^{(1)}(x)\bigr|^2}{2 w_\xi(x)}\right)^2\right]_+,
\end{equation}
with unique Lagrange multiplier $\lambda_{\ell,p} = \lambda_\ell(\xi; B) > 0$ solving
\[
\int_0^\infty \bigl|h_\ell^{(1)}(x)\bigr|^2 \left[1 - \frac{\lambda_{\ell,p}\,|h_\ell^{(1)}(x)|^2}{2 w_\xi(x)}\right]_+\dd x = B.
\]
\item \textbf{Global finiteness:} The series in \eqref{eq:psi_law} converges exponentially for every $\xi > 0$, defining a continuous globally bounded function $\Psi : (0,\infty) \to (0,\infty)$ with $\sup_{\xi>0}\Psi_{\mathrm{gen}}(\xi) < \infty$ and $\sup_{\xi>0}\Psi_{\mu=1}(\xi) < \infty$.
\item \textbf{Exact subwavelength $R^3 T^5$ law:} Letting $u_5 := 5 + W_0(-5\ee^{-5}) \approx 4.965114$ and $M_5 := \max_{u>0} u^5/(\ee^u - 1) = u_5^5/(\ee^{u_5} - 1) \approx 21.201436$, as $\xi \to 0^+$,
\begin{equation}\label{eq:small_xi}
\Psi_{\mathrm{gen}}(\xi) = \frac{90 M_5}{\pi^3}\,\xi + O(\xi^3) \approx 61.5401\,\xi,
\qquad
\Psi_{\mu=1}(\xi) = \frac{60 M_5}{\pi^3}\,\xi + O(\xi^3) \approx 41.0267\,\xi,
\end{equation}
corresponding asymptotically to $\Prad(T) \le 6 M_5 R^3 (\kB T)^5/(\hbar^4 c^3)\,(1 + O(\xi^2))$ ($\mathrm{gen}$) and $\Prad(T) \le 4 M_5 R^3 (\kB T)^5/(\hbar^4 c^3)\,(1 + O(\xi^2))$ ($\mu=1$). Consequently, broadband super-Planckian emission relative to $4\pi R^2 \sigma T^4$ is strictly impossible below a universal critical radius $\xi_{\mathrm{crit}} > 0$.
\item \textbf{Exact macroscopic Stefan--Boltzmann recovery and Airy-caustic correction:} As $\xi \to \infty$, both $\Psi_{\mathrm{gen}}(\xi)$ and $\Psi_{\mu=1}(\xi)$ recover the Stefan--Boltzmann law with the identical leading Airy-caustic asymptotic:
\begin{equation}\label{eq:large_xi}
\Psi(\xi) = 1 + C_{\mathrm{Airy}}\,\xi^{-2/3}(\ln\xi)^{2/3}\bigl(1 + o(1)\bigr),
\qquad
C_{\mathrm{Airy}} := \frac{15}{\pi^4} 2^{-2/3}\Gamma\!\left(\frac{10}{3}\right)\zeta\!\left(\frac{10}{3}\right) \approx 0.309215.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Dimensionless normalization).}
Changing variables $\omega = c x/R$ in \eqref{eq:fdt} yields $\Prad(T) = \frac{\hbar c^2}{2\pi R^2}\sum_\alpha \int_0^\infty w_\xi(x) e_\alpha(x)\,\dd x$. Dividing by $\PSB(R,T) = \frac{\pi^3}{15}\frac{\hbar c^2}{R^2}\xi^4$ produces the prefactor $\frac{15}{2\pi^4\xi^4}$ in \eqref{eq:psi_law}.

\textbf{Step 2 (Closed-form convex optimization).}
Fix $\ell \ge 1$, $\xi > 0$, and $B > 0$, and substitute $r(x) := \sqrt{1 - e(x)} \in [0,1]$, so $e = 1 - r^2$ and $1 - \sqrt{1 - e} = 1 - r$. The channel problem becomes
\[
I_\ell(\xi;B) = \sup_{r:(0,\infty)\to[0,1]}\left\{\int_0^\infty w_\xi(x)(1-r(x)^2)\,\dd x \;\Big|\; \int_0^\infty |h_\ell^{(1)}(x)|^2(1-r(x))\,\dd x \le B\right\}.
\]
Because $\int_0^\infty |h_\ell^{(1)}(x)|^2\,\dd x = +\infty$ (Lemma~\ref{lem:hankel}(iii)), the constraint is strictly binding. For any $\lambda > 0$, the pointwise concave maximizer of $w_\xi(x)(1-r^2) - \lambda |h_\ell^{(1)}(x)|^2(1-r)$ over $r \in [0,1]$ is $r_\lambda(x) := \min(1, \lambda |h_\ell^{(1)}(x)|^2 / (2 w_\xi(x)))$. Let $g_\ell(x) := 2 w_\xi(x)/|h_\ell^{(1)}(x)|^2$; since $g_\ell(x) \to 0$ at both $0^+$ and $+\infty$, $M_{\ell,\xi} := \max_{x>0} g_\ell(x) \in (0,\infty)$. The constraint integral $G(\lambda) := \int_0^\infty |h_\ell^{(1)}(x)|^2(1-r_\lambda(x))\,\dd x$ vanishes for $\lambda \ge M_{\ell,\xi}$, is continuous and strictly decreasing on $(0, M_{\ell,\xi})$, and diverges to $+\infty$ as $\lambda \downarrow 0$ by monotone convergence. Thus there is a unique $\lambda^* \in (0, M_{\ell,\xi})$ with $G(\lambda^*) = B$. For any feasible $r$,
\[
\int_0^\infty w_\xi(1-r^2)\,\dd x \le \int_0^\infty \bigl[w_\xi(1-r^2) + \lambda^*(B - |h_\ell^{(1)}|^2(1-r))\bigr]\dd x \le \int_0^\infty w_\xi(1-r_{\lambda^*}^2)\,\dd x,
\]
with equality iff $r = r_{\lambda^*}$ a.e., proving \eqref{eq:opt_e}.

\textbf{Step 3 (Exponential convergence).}
Using $1-\sqrt{1-e} \ge e/2$, $w_\xi(x) \le \xi$, and strict monotonicity of $|h_\ell^{(1)}|^2$ (Lemma~\ref{lem:hankel}(ii)), splitting $(0,\infty)$ at any $x_0 > 0$ gives
\begin{equation}\label{eq:split}
I_\ell(\xi;B) \le \frac{2 B\,\xi}{|h_\ell^{(1)}(x_0)|^2} + \int_{x_0}^\infty w_\xi(x)\,\dd x.
\end{equation}
For $\ell > 4\xi$, taking $x_0 = \ell/2$ yields $|h_\ell^{(1)}(\ell/2)|^2 \ge ((2\ell-1)!!)^2(\ell/2)^{-2\ell-2} \ge c\,\ell^{-2}(4/\ee)^{2\ell}$ while $\int_{\ell/2}^\infty w_\xi\,\dd x \le C\ell\xi\ee^{-\ell/(2\xi)}$. Hence \eqref{eq:psi_law} converges exponentially and uniformly on compact subsets of $(0,\infty)$ to a continuous function $\Psi(\xi)$.

\textbf{Step 4 (Exact small-$\xi$ asymptotics).}
For $\ell \ge 2$, Lemma~\ref{lem:hankel}(iii) gives $|h_\ell^{(1)}(x)|^2 \ge ((2\ell-1)!!)^2 x^{-2\ell-2}$, hence $I_\ell(\xi;B) \le \frac{2B}{((2\ell-1)!!)^2}\xi^{2\ell+3}\sup_{u>0}\frac{u^{2\ell+3}}{\ee^u - 1} = O(\xi^{2\ell+3})$, so $\sum_{\ell\ge 2}(2\ell+1)I_\ell = O(\xi^7)$ contributes $+O(\xi^3)$ to $\Psi(\xi)$. For $\ell = 1$, $|h_1^{(1)}(x)|^2 = x^{-4} + x^{-2} > x^{-4}$ yields the upper bound $I_1(\xi;B) \le 2B\xi^5 M_5$. For the matching lower bound, taking $1 - r(x) = \delta\,\mathbf{1}_{|x - \xi u_5| \le \xi\sqrt{\delta}}$ with $\delta$ solving $\int |h_1^{(1)}|^2(1-r)\,\dd x = B$ forces $\delta = \Theta(\xi^2) \to 0$, so $1 - r^2 = 2(1-r)(1-O(\xi^2))$ and $I_1(\xi;B) \ge 2B\xi^5 M_5(1 - O(\xi^2))$. Summing the three dipole modes ($m=-1,0,1$) with $B_{1,\mathrm{TM}} + B_{1,\mathrm{TE}} = 2\pi$ ($\mathrm{gen}$) or $4\pi/3$ ($\mu=1$) yields \eqref{eq:small_xi}.

\textbf{Step 5 (Exact large-$\xi$ Airy-caustic asymptotics).}
Set $\nu := \ell + \frac{1}{2}$. By Olver's uniform Airy asymptotic expansion \cite{DLMF} of $h_\ell^{(1)}(x) = \sqrt{\pi/(2x)}\,H_\nu^{(1)}(x)$ for $x = \nu - (\nu/2)^{1/3} t$ ($1 \ll t \ll \nu^{4/15}$),
\[
\bigl|h_\ell^{(1)}(x)\bigr|^2 = \frac{\pi}{2x}\left(\frac{2}{\nu}\right)^{2/3}\bigl(\operatorname{Ai}(t)^2 + \operatorname{Bi}(t)^2\bigr)(1+o(1)) = \frac{1}{2^{1/3}\nu^{5/3}\sqrt{t}}\,\ee^{\frac{4}{3}t^{3/2}}\bigl(1 + O(t^{-3/2} + t^{5/2}\nu^{-2/3})\bigr),
\]
while for $x > \nu + \nu^{1/3}t$, $|h_\ell^{(1)}(x)|^2 = (x\sqrt{x^2-\nu^2})^{-1}(1 + O(t^{-3/2}))$.

\emph{Upper bound:} Fix $\varepsilon \in (0,1/4)$. Modes $\ell < L_0(\varepsilon)$ contribute $O(\xi^{-2})$ and modes $\ell > 10\xi\ln\xi$ contribute $O(\xi^{-4})$ by \eqref{eq:split}. On the bulk $L_0(\varepsilon) \le \ell \le 10\xi\ln\xi$, set $x_0(\ell) := \nu - (\nu/2)^{1/3} t_+(\ell)$ with $t_+(\ell) := (\frac{1+\varepsilon}{4}\ln\nu)^{2/3} \ll \nu^{4/15}$. On $(0,x_0(\ell)]$, $-\frac{\dd}{\dd x}\ln|h_\ell^{(1)}|^2 \ge 2^{4/3}\nu^{-1/3}t_+^{1/2}(1-o(1)) \gg \xi^{-1} \ge -\frac{\dd}{\dd x}\ln w_\xi$, so $w_\xi/|h_\ell^{(1)}|^2$ achieves its maximum at $x_0(\ell)$, giving
\[
I_\ell\!\left(\xi;\frac{\pi}{\ell}\right) \le \frac{2\pi}{\ell}\frac{w_\xi(x_0(\ell))}{|h_\ell^{(1)}(x_0(\ell))|^2} + \int_{x_0(\ell)}^\infty w_\xi(x)\,\dd x.
\]
Since $|h_\ell^{(1)}(x_0(\ell))|^2 \asymp \nu^{-(4-\varepsilon)/3}\allowbreak t_+^{-1/2}$, summing the first term against $2(2\ell+1)$ yields $O(\xi^{(10-\varepsilon)/3}\allowbreak(\ln\xi)^{1/3})$, which is $o(\xi^{-2/3})$ after dividing by $\xi^4$. Inverting $x_0(\ell) \le x$ gives $\ell \le \ell_+(x) = x + (x/2)^{1/3}\allowbreak(\frac{1+\varepsilon}{4}\ln_+ x)^{2/3} + O(1)$ (where $\ln_+ x := \max(\ln x, 0)$), so by Tonelli's theorem
\[
\sum_{\ell=1}^{\infty}2(2\ell+1)\int_{x_0(\ell)}^\infty w_\xi(x)\,\dd x = \int_0^\infty w_\xi(x)\Bigl[2x^2 + 2\cdot 2^{-2/3}(1+\varepsilon)^{2/3}x^{4/3}(\ln_+ x)^{2/3} + O(x)\Bigr]\dd x.
\]
Scaling $x = \xi u$ and using $\int_0^\infty \frac{u^3\,\dd u}{\ee^u-1} = \frac{\pi^4}{15}$ and $\int_0^\infty \frac{u^{7/3}\,\dd u}{\ee^u-1} = \Gamma(\frac{10}{3})\zeta(\frac{10}{3})$, then letting $\varepsilon \downarrow 0$, proves $\limsup_{\xi\to\infty}(\Psi_{\mathrm{gen}}(\xi)-1)/(\xi^{-2/3}(\ln\xi)^{2/3}) \le C_{\mathrm{Airy}}$.

\emph{Matching lower bound (valid for both $\mathrm{gen}$ and $\mu=1$):} Fix $\varepsilon \in (0,1/4)$, set $x_{\mathrm{hi}}(\xi) := 4\xi\ln\xi$, and split the active range $1 \le \ell \le \xi\ln\xi$ at $\ell_1(\xi) := \lfloor \xi(\ln\xi)^{-2}\rfloor$.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item For $1 \le \ell < \ell_1(\xi)$, set $e_\ell^{\mathrm{test}}(x) := \mathbf{1}_{[\nu,\,x_{\mathrm{hi}}(\xi)]}(x)$. By Watson's strict Bessel modulus inequality $J_\nu(x)^2 + Y_\nu(x)^2 < \frac{2}{\pi}(x^2-\nu^2)^{-1/2}$ for all $x > \nu \ge 1/2$ \cite{DLMF},
\[
\int_\nu^{x_{\mathrm{hi}}(\xi)} \bigl|h_\ell^{(1)}(x)\bigr|^2\,\dd x < \int_\nu^{x_{\mathrm{hi}}(\xi)} \frac{\dd x}{x\sqrt{x^2-\nu^2}} < \frac{\pi}{2\nu} = \frac{\pi}{2\ell+1} \le B_{\ell,p},
\]
so $e_\ell^{\mathrm{test}}$ is strictly feasible for every $\ell \ge 1$ even in the non-magnetic TE class. Replacing $x_-(\ell)$ by $\nu$ on $1 \le \ell < \ell_1(\xi)$ forfeits at most $O(\xi^{-4}\sum_{\ell=1}^{\ell_1(\xi)} \ell\,\xi\,\ell^{1/3}(\ln\ell)^{2/3}) = O(\xi^{-2/3}(\ln\xi)^{-4}) = o(\xi^{-2/3}(\ln\xi)^{2/3})$ in $\Psi_{\mu=1}(\xi)$.
\item For $\ell_1(\xi) \le \ell \le \xi\ln\xi$, set $e_\ell^{\mathrm{test}}(x) := \mathbf{1}_{[x_-(\ell),\,x_{\mathrm{hi}}(\xi)]}(x)$, where $x_-(\ell) := \nu - (\nu/2)^{1/3}t_-(\ell)$ and $t_-(\ell) := (\frac{1-\varepsilon}{4}\ln\nu)^{2/3} \ll \nu^{4/15}$. On $[\nu, x_{\mathrm{hi}}(\xi)]$, Watson's inequality gives
\[
\int_\nu^{x_{\mathrm{hi}}} \bigl|h_\ell^{(1)}(x)\bigr|^2\,\dd x < \frac{1}{\nu}\arccos\!\left(\frac{\nu}{x_{\mathrm{hi}}}\right) = \frac{\pi}{2\nu} - \frac{1}{x_{\mathrm{hi}}}\bigl(1+O(\nu^2/x_{\mathrm{hi}}^2)\bigr) \le \frac{\pi}{2\nu} - \frac{1}{5\xi\ln\xi}
\]
(since $\nu/x_{\mathrm{hi}} \le 1/4 + o(1)$). On $[x_-(\ell),\nu]$, since $\nu \ge \xi(\ln\xi)^{-2}$, Airy integration gives $\int_{x_-(\ell)}^\nu |h_\ell^{(1)}|^2\,\dd x = O(\nu^{-1-\varepsilon/3}(\ln\nu)^{-2/3}) = O(\xi^{-1-\varepsilon/3}(\ln\xi)^{4/3+2\varepsilon/3}) \ll (5\xi\ln\xi)^{-1}$. Thus $\int_{x_-(\ell)}^{x_{\mathrm{hi}}} |h_\ell^{(1)}|^2\,\dd x < \frac{\pi}{2\nu} = \frac{\pi}{2\ell+1} \le B_{\ell,p}$ for all sufficiently large $\xi$, making $e_\ell^{\mathrm{test}}$ strictly feasible for both $\mathrm{gen}$ and $\mu=1$.
\end{itemize}
Summing via Tonelli's theorem---noting that discarding $\ell > \xi\ln\xi$ omits at most $O(\xi^{-1}(\ln\xi)^3)$ and truncating $x > 4\xi\ln\xi$ omits at most $O(\xi^{-4}(\ln\xi)^3)$, both $o(\xi^{-2/3}(\ln\xi)^{2/3})$---and letting $\varepsilon \downarrow 0$ yields $\liminf_{\xi\to\infty}(\Psi_{\mu=1}(\xi)-1)/(\xi^{-2/3}(\ln\xi)^{2/3}) \ge C_{\mathrm{Airy}}$. Since $\Psi_{\mu=1} \le \Psi_{\mathrm{gen}}$, both classes share \eqref{eq:large_xi}. Finally, continuity on $(0,\infty)$ together with $\Psi(0^+) = 0$ and $\Psi(\infty) = 1$ proves global boundedness (ii).
\end{proof}

\begin{remark}[Physical origin of the identical $\mathrm{gen}$ and $\mu=1$ Airy prefactor]\label{rem:airy_te}
Because the Planck distribution exponentially suppresses frequencies above $x_{\mathrm{hi}} \sim 4\xi\ln\xi$, every bulk non-magnetic TE mode with $\ell \sim \xi$ (specifically $\ell \ge \xi(\ln\xi)^{-2}$) can forfeit emissivity above $x_{\mathrm{hi}}$ and reinvest the saved budget $\sim (4\xi\ln\xi)^{-1} \gg \nu^{-1-\varepsilon/3}(\ln\nu)^{-2/3}$ below the turning point $x = \nu$. That reinvestment on the bulk modes produces the same leading $C_{\mathrm{Airy}}\xi^{-2/3}(\ln\xi)^{2/3}$ law as $\xi \to \infty$, although at all finite $\xi \in [1,100]$ the smaller TE budget still suppresses the TE-only normalized ceiling $\Psi_{\mathrm{TE}}^{\mu=1}(\xi) := \frac{15}{\pi^4\xi^4}\sum_{\ell=1}^\infty (2\ell+1) I_\ell(\xi; \pi/(2\ell+1))$ (so that $\Psi_{\mu=1}^{\mathrm{nl}} = \frac{1}{2}(\Psi_{\mathrm{gen}}^{\mathrm{nl}} + \Psi_{\mathrm{TE}}^{\mu=1})$) substantially below $\Psi_{\mathrm{TM}} - 1 = \Psi_{\mathrm{gen}}^{\mathrm{nl}} - 1$ (Section~\ref{sec:numerics}).
\end{remark}

\section{Unified Herglotz--Chu and Nonlinear Purcell Polarizability Law}\label{sec:purcell}

\begin{theorem}[Nonlinear Purcell Sum Rule and Unified All-Scale Law]\label{thm:purcell}
Let $\mathcal{B} \in \mathcal{P}(B_R)$ obey relativistic front-speed causality \textbf{(H4)} inside $B_R$ and have finite static electric and magnetic polarizability tensors $\balpha_e(0), \balpha_m(0) \in \R^{3\times 3}$ (SI volume units, Section~\ref{sec:setup}), and define $\Pi(\mathcal{B}) := \frac{1}{3 R^3}\Tr(\balpha_e(0) + \balpha_m(0))$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
\item \textbf{Exact nonlinear global polarizability sum rule:} Both $e_\alpha$ and $a_\alpha$ obey
\begin{equation}\label{eq:nl_purcell}
\sum_{\ell=1}^{\infty}\sum_{m=-\ell}^{\ell}\sum_{p\in\{\mathrm{TM},\mathrm{TE}\}} \int_0^\infty \frac{1 - \sqrt{1 - e_{\ell,m,p}(x)}}{x^4}\,\dd x \le \frac{1}{2}\Pi(\mathcal{B}),
\end{equation}
and identically for $a_{\ell,m,p}(x)$, without assuming spherical symmetry or reciprocity. For any non-bianisotropic body in $B_R$ with zero static magnetoelectric coupling and electrically/magnetically passive response $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$, $\frac{1}{2}(\bmu(s)+\bmu(s)^T)\succeq\bI$ on real $s > 0$ (covering arbitrary finite static limits $\beps(0^+),\bmu(0^+)\succeq\bI$, Ohmic/Drude/PEC conductors, and superconductors), $\frac{1}{2}\Pi(\mathcal{B}) \le 4\pi$; for any non-bianisotropic, non-magnetic body obeying the hypotheses of Theorem~\ref{thm:nonmag} ($\mu \equiv \mu_0$ and $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ on $s > 0$, which forces $\balpha_m(0) \preceq \mathbf{0}$), $\frac{1}{2}\Pi(\mathcal{B}) \le 2\pi$.
\item \textbf{Unified all-scale closed-form ceiling:} For $\Pi(\mathcal{B}) > 0$, coupling \eqref{eq:thm1}, \eqref{eq:thm2}, and \eqref{eq:nl_purcell} yields $\Prad(T) \le 4\pi R^2 \sigma T^4\,\Psi_{\mathrm{unif}}(\xi;\Pi)$ with the single continuous, compactly supported optimal profile (at $\Pi(\mathcal{B}) = 0$, \eqref{eq:nl_purcell} forces $e_\alpha = 0$ a.e.\ and $\Prad(T) = 0$)
\begin{equation}\label{eq:unif_e}
e_{\ell,p}^*(x) = \left[1 - \left(\frac{\lambda_{\ell,p}\,|h_\ell^{(1)}(x)|^2 + \mu_{\mathrm{P}}\,x^{-4}}{2 w_\xi(x)}\right)^2\right]_+,
\end{equation}
where the dual multipliers $\lambda_{\ell,p} \ge 0$ and $\mu_{\mathrm{P}} \ge 0$ satisfy complementary slackness with \eqref{eq:thm1}--\eqref{eq:thm2} and \eqref{eq:nl_purcell} (in particular, low-$\ell$ Herglotz--Chu constraints may be slack, $\lambda_{\ell,p} = 0$, when $\mu_{\mathrm{P}} > 0$), computed via the exact one-dimensional convex dual
\begin{equation}\label{eq:unif_dual}
\Psi_{\mathrm{unif}}(\xi;\Pi) = \inf_{\mu_{\mathrm{P}} \ge 0}\left\{\frac{15}{2\pi^4\xi^4}\left[\frac{\mu_{\mathrm{P}}\Pi}{2} + \sum_{\ell=1}^{\infty}(2\ell+1)\Bigl(\widehat{I}_\ell(\xi,\mu_{\mathrm{P}};B_{\ell,\mathrm{TM}}) + \widehat{I}_\ell(\xi,\mu_{\mathrm{P}};B_{\ell,\mathrm{TE}})\Bigr)\right]\right\},
\end{equation}
where $\widehat{I}_\ell(\xi,\mu_{\mathrm{P}};B) := \sup_{0\le r\le 1}\{\int_0^\infty [w_\xi(1-r^2) - \mu_{\mathrm{P}} x^{-4}(1-r)]\,\dd x : \int_0^\infty |h_\ell^{(1)}|^2(1-r)\,\dd x \le B\}$.
\item \textbf{Shape-dependent subwavelength ceiling for arbitrary slender bodies:} For any $\mathcal{B} \in \mathcal{P}(B_R)$ obeying \textbf{(H4)} and all $T > 0$,
\begin{equation}\label{eq:shape_t5}
\Prad(T) \le \frac{M_5}{6\pi}\Tr\bigl(\balpha_e(0) + \balpha_m(0)\bigr)\frac{(\kB T)^5}{\hbar^4 c^3}.
\end{equation}
In particular, $\Psi_{\mathrm{unif}}^{\mathrm{gen}}(\xi) \sim \frac{60 M_5}{\pi^3}\xi \approx 41.0267\,\xi$ ($\Pi = 8\pi$) and $\Psi_{\mathrm{unif}}^{\mu=1}(\xi) \sim \frac{30 M_5}{\pi^3}\xi \approx 20.5134\,\xi$ ($\Pi = 4\pi$) as $\xi \to 0^+$, while $\Psi_{\mathrm{unif}}(\xi;\Pi) \le \Psi(\xi) \to 1$ as $\xi \to \infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Isotropic VSW optical theorem and quadratic bound).}
In the vacuum-referenced VSW basis ($\bS_{\mathrm{vac}} = \bI$), an incident plane wave $(\hatk,\hate)$ with regular VSW expansion $\mathbf{a}_{\mathrm{inc}}(\hatk,\hate)$ satisfies $\sigma_{\mathrm{ext}}(\hatk,\hate;k) = \frac{2\pi}{k^2}\RePart[\mathbf{a}_{\mathrm{inc}}^\dagger(\bI - \bS(k))\mathbf{a}_{\mathrm{inc}}]$. By $SO(3)$ Schur's lemma, $\langle \mathbf{a}_{\mathrm{inc}}\mathbf{a}_{\mathrm{inc}}^\dagger\rangle_{\Omega,\mathrm{pol}} = \frac{1}{2}\bI$ (matching the exact Mie cross section $\frac{2\pi}{k^2}\sum_\ell(2\ell+1)\RePart(a_\ell + b_\ell)$), so for any scatterer $\mathcal{B} \in \mathcal{P}(B_R)$,
\[
\langle\sigma_{\mathrm{ext}}(k)\rangle_{\Omega,\mathrm{pol}} = \frac{\pi}{k^2}\sum_\alpha \bigl(1 - \RePart S_{\alpha\alpha}(k)\bigr).
\]
For every channel $\alpha$ (reciprocal or nonreciprocal), $e_\alpha = 1 - \sum_\beta |S_{\alpha\beta}|^2 \le 1 - |S_{\alpha\alpha}|^2 \le 1 - (\RePart S_{\alpha\alpha})^2$, so $\RePart S_{\alpha\alpha} \le \sqrt{1 - e_\alpha}$ and hence $1 - \RePart S_{\alpha\alpha} \ge 1 - \sqrt{1 - e_\alpha} \ge 0$ unconditionally (regardless of the sign of $\RePart S_{\alpha\alpha}$); the identical bound holds for $a_\alpha$ using $\sum_\beta |S_{\beta\alpha}|^2$.

\textbf{Step 2 (Sohl--Gustafsson--Kristensson causal sum rule).}
For fixed $(\hatk,\hate)$ and $\hath = \hatk\times\hate$, relativistic causality of the forward scattering amplitude $f(\hatk,\hate;k)$ and the optical theorem $\sigma_{\mathrm{ext}}(\hatk,\hate;k) = \frac{4\pi}{k}\ImPart f(\hatk,\hate;k)$ yield the integrated extinction sum rule \cite{Purcell1969,Sohl2007}
\[
\frac{2}{\pi}\int_0^\infty \frac{\sigma_{\mathrm{ext}}(\hatk,\hate;k)}{k^2}\,\dd k \le \hate^T\balpha_e(0)\hate + \hath^T\balpha_m(0)\hath + \hate^T\balpha_{em}(0)\hath + \hath^T\balpha_{me}(0)\hate.
\]
Averaging uniformly over $(\hatk,\hate) \in SO(3)$ gives $\langle\hat{e}_i\hat{e}_j\rangle = \langle\hat{h}_i\hat{h}_j\rangle = \frac{1}{3}\delta_{ij}$ while $\langle\hat{e}_i\hat{h}_j\rangle = 0$ (since $\hatk\mapsto -\hatk$ flips $\hath$ at fixed $\hate$, canceling chiral/bianisotropic cross terms). Substituting Step 1 with $x = kR$ and applying Tonelli's theorem to the nonnegative terms $1-\sqrt{1-e_\alpha(x)}$ gives
\[
\pi R^3 \sum_\alpha \int_0^\infty \frac{1 - \sqrt{1 - e_\alpha(x)}}{x^4}\,\dd x \le \int_0^\infty \frac{\langle\sigma_{\mathrm{ext}}(k)\rangle_{\Omega,\mathrm{pol}}}{k^2}\,\dd k \le \frac{\pi}{6}\Tr\bigl(\balpha_e(0)+\balpha_m(0)\bigr),
\]
proving \eqref{eq:nl_purcell}. To verify the universal bounding-sphere caps for any non-bianisotropic body with $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ and $\frac{1}{2}(\bmu(s)+\bmu(s)^T)\succeq\bI$ on $s > 0$, compare its quasi-static potential $\phi$ ($\phi \sim -\bE_0\cdot\br + \frac{\balpha_e(s)\bE_0\cdot\br}{4\pi r^3}$ outside $B_R$, $\nabla\cdot(\beps(s)\nabla\phi) = 0$ in $B_R$) against the PEC sphere potential $\phi_{\mathrm{PEC}}$ ($\phi_{\mathrm{PEC}} = 0$ on $\partial B_R$, $\phi_{\mathrm{PEC}} \sim -\bE_0\cdot\br + \frac{R^3\bE_0\cdot\br}{r^3}$): Green's identity on $\R^3\setminus B_R$ and integration by parts in $B_R$ yield $4\pi R^3|\bE_0|^2 - \bE_0^T\balpha_e(s)\bE_0 = \int_{\R^3\setminus B_R}|\nabla(\phi - \phi_{\mathrm{PEC}})|^2\,\dd V + \langle\nabla\phi, \beps(s)\nabla\phi\rangle_{L^2(B_R)} \ge 0$ (even for non-symmetric, nonlocal, or singular Ohmic/PEC $\beps(s)$), giving $\balpha_e(0) \preceq 4\pi R^3\bI_3$ as $s \to 0^+$, and identically $\balpha_m(0) \preceq 4\pi R^3\bI_3$. When $\mathcal{B}$ obeys Theorem~\ref{thm:nonmag} ($\mu \equiv \mu_0$ and $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ on $s > 0$), exciting with uniform $\bH_0$ on $s > 0$ ($\tilde{\bE} := \bE/s = \tilde{\bE}_0 + \tilde{\bE}_{\mathrm{sc}}$, $\tilde{\bE}_0 = -\frac{\mu_0}{2}(\bH_0\times\br)$, $\nabla\times\tilde{\bE}_{\mathrm{sc}} = -\mu_0\bH_{\mathrm{sc}}$, $\nabla\times\bH_{\mathrm{sc}} = \mathbf{J}_{\mathrm{ind}} = s^2\varepsilon_0(\beps(s)-\bI)\tilde{\bE}$) yields $-\mu_0\bH_0^T\balpha_m(0)\bH_0 = \mu_0\int_{\R^3}|\bH_{\mathrm{sc}}|^2\,\dd V + \lim_{s\to 0^+}s^2\varepsilon_0\langle\tilde{\bE}, (\beps(s)-\bI)\tilde{\bE}\rangle_{L^2(B_R)} \ge 0$, proving $\balpha_m(0) \preceq \mathbf{0}$ and hence $\frac{1}{2}\Pi \le 4\pi$ ($\mathrm{gen}$) and $\le 2\pi$ ($\mu=1$).

\textbf{Step 3 (Convex duality and shape ceiling).}
Setting $r_\alpha = \sqrt{1 - e_\alpha} \in [0,1]$, introducing the single dual multiplier $\mu_{\mathrm{P}} \ge 0$ for \eqref{eq:nl_purcell} decouples the channels into $\widehat{I}_\ell(\xi,\mu_{\mathrm{P}};B_{\ell,p})$, solved identically to Step 2 of Theorem~\ref{thm:psi} with $\lambda_{\ell,p} \ge 0$ enforcing complementary slackness on the per-channel constraint. Slater's condition holds at $r_\alpha \equiv 1$ for $\Pi > 0$, yielding strong duality \eqref{eq:unif_e}--\eqref{eq:unif_dual}. Evaluating \eqref{eq:unif_dual} at $\mu_{\mathrm{P}} = 2\sup_{x>0} x^4 w_\xi(x) = 2\xi^5 M_5$ forces $r_{\ell,p}^* \equiv 1$ and $\widehat{I}_\ell = 0$, proving \eqref{eq:shape_t5} for all shapes and temperatures; evaluating at $\mu_{\mathrm{P}} = 0$ yields $\Psi_{\mathrm{unif}}(\xi;\Pi) \le \Psi(\xi) \to 1$ as $\xi \to \infty$.
\end{proof}

\begin{corollary}[Dielectric-Volume and Thin-Film Broadband Ceiling]\label{cor:thinfilm}
Let $\mathcal{B} \in \mathcal{P}(B_R)$ obey \textbf{(H4)} and the hypotheses of Theorem~\ref{thm:nonmag} (non-bianisotropic, $\mu \equiv \mu_0$, and electrically passive $s\beps(s)$ on $\Cp$ with $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ on $s>0$) with volume $V$ and finite static relative permittivity tensor $\beps(0^+) := \lim_{s\to 0^+}\beps(s)$ satisfying $\bI \preceq \beps(0^+) \preceq \varepsilon_s \bI$ for a scalar constant $\varepsilon_s \ge 1$ (finiteness of the full tensor $\beps(0^+)$ excludes $\boldsymbol{\sigma}/s$ Ohmic and dissipationless $\mathbf{C}/s$ Hall poles, while positive-realness of $s\beps(s)$ on $\Cp$ then forces $\beps(0^+)$ to be real symmetric so this Loewner ordering is well-defined and includes any homogeneous isotropic dielectric nanostructure of arbitrary topology). Then the classical electrostatic trace bound $\Tr\balpha_e(0) \le V(\varepsilon_s - 1)(2 + \varepsilon_s^{-1})$ \cite{Lipton1993,Sohl2007} and $\balpha_m(0) \preceq \mathbf{0}$ combine with \eqref{eq:shape_t5} to yield
\begin{equation}\label{eq:thinfilm_bound}
\Prad(T) \le \frac{M_5}{6\pi}\,V(\varepsilon_s - 1)\bigl(2 + \varepsilon_s^{-1}\bigr)\frac{(\kB T)^5}{\hbar^4 c^3}.
\end{equation}
In particular, for a slab, membrane, or nanoribbon of uniform thickness $t$ and one-sided face area $A_{\mathrm{face}}$ ($V = t A_{\mathrm{face}}$, two-sided face area $2 A_{\mathrm{face}}$), normalizing by the two-sided face blackbody power $2 A_{\mathrm{face}}\sigma T^4$ gives the exact, shape-independent thin-film broadband ceiling
\begin{equation}\label{eq:thinfilm_ratio}
\frac{\Prad(T)}{2 A_{\mathrm{face}}\sigma T^4} \le \frac{5 M_5}{\pi^3}(\varepsilon_s - 1)\bigl(2 + \varepsilon_s^{-1}\bigr)\frac{t}{\lambda_T},
\qquad
\frac{5 M_5}{\pi^3} \approx 3.418894, \quad \lambda_T = \frac{\hbar c}{\kB T}.
\end{equation}
\end{corollary}

\begin{proof}
Because $\mu \equiv \mu_0$ implies $\balpha_m(0) \preceq \mathbf{0}$, and $\beps(0^+) \preceq \varepsilon_s\bI$ implies $\balpha_e(\beps(0^+)) \preceq \balpha_e(\varepsilon_s\bI)$ by electrostatic Dirichlet variational monotonicity \cite{Sohl2007}, applying the Hashin--Shtrikman / Lipton isotropic variational trace inequality for arbitrary shapes \cite{Lipton1993,Sohl2007} yields $\Tr(\balpha_e(0) + \balpha_m(0)) \le \Tr\balpha_e(\varepsilon_s\bI) \le V(\varepsilon_s - 1)(2 + \varepsilon_s^{-1})$. Substituting into \eqref{eq:shape_t5} yields \eqref{eq:thinfilm_bound}, and dividing by $2 A_{\mathrm{face}}\sigma T^4 = \frac{\pi^2}{30}A_{\mathrm{face}}\frac{(\kB T)^4}{\hbar^3 c^2}$ with $V = t A_{\mathrm{face}}$ yields \eqref{eq:thinfilm_ratio}.
\end{proof}

\section{Nonequilibrium Conductance, Entropy Production, and Two-Body Far-Field Heat Exchange}\label{sec:twobody}

\begin{theorem}[Nonequilibrium Radiative Exchange and Two-Body Far-Field Ceiling]\label{thm:twobody}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
\item \textbf{Single body in a thermal bath:} Let $\mathcal{B} \in \mathcal{P}(B_R)$ at temperature $T_1 > 0$ sit in an equilibrium blackbody bath at $T_2 > 0$ ($\xi_j := R\kB T_j/(\hbar c)$). At $T_1 = T_2$, $\Pnet = \dot{\Sigma}_{\mathrm{rad}} = 0$; for $T_1 > T_2$, the net outward heat flux $\Pnet(T_1,T_2)$ and radiative entropy production rate $\dot{\Sigma}_{\mathrm{rad}}(T_1,T_2) := \Pnet(T_1,T_2)\allowbreak(T_2^{-1} - T_1^{-1})$ obey $\Pnet(T_1,T_2) \le \Pnet^{\max}(R,T_1,T_2)$, computed by Theorems~\ref{thm:psi}--\ref{thm:purcell} with the strictly positive kernel $w_{\xi_1}(x) - w_{\xi_2}(x)$ (and symmetrically $|\Pnet(T_1,T_2)| \le \Pnet^{\max}(R,T_2,T_1)$ for $T_1 < T_2$). In linear response ($T_1 \to T_2 = T$ from either side), the radiative thermal conductance satisfies
\begin{equation}\label{eq:Grad}
\Grad(R,T) := \left.\frac{\partial\Pnet}{\partial T_1}\right|_{T_1=T_2=T} \le 16\pi R^2 \sigma T^3\,\Psi_G(\xi),
\end{equation}
where $\Psi_G(\xi) := \frac{15}{8\pi^4 \xi^3}\sum_{\ell=1}^\infty (2\ell+1)(I_\ell^{(G)}(\xi; B_{\ell,\mathrm{TM}}) + I_\ell^{(G)}(\xi; B_{\ell,\mathrm{TE}}))$ (and analogously with the Purcell term under Theorem~\ref{thm:purcell}) is evaluated using Theorems~\ref{thm:psi}--\ref{thm:purcell} with kernel $w_\xi^{(G)}(x) := (x/\xi)^2\ee^{x/\xi}/(\ee^{x/\xi}-1)^2$, satisfying $\Psi_G(\xi) \to 1$ as $\xi \to \infty$ and exact subwavelength slopes $\Psi_G^{\mathrm{gen}}(\xi) \sim \frac{45 M_6}{2\pi^3}\xi \approx 84.3456\,\xi$, $\Psi_G^{\mu=1,\mathrm{HC}}(\xi) \sim \frac{15 M_6}{\pi^3}\xi \approx 56.2304\,\xi$, and $\Psi_G^{\mu=1,\mathrm{unif}}(\xi) \sim \frac{15 M_6}{2\pi^3}\xi \approx 28.1152\,\xi$ (under \textbf{(H4)} and the non-magnetic hypotheses of Theorem~\ref{thm:nonmag}), where $M_6 := \max_{u>0} u^6\ee^u/(\ee^u-1)^2 \approx 116.232978$ (attained at $u_6 \approx 5.969409$).
\item \textbf{Two-body far-field heat exchange:} Let $\mathcal{B}_1 \in \mathcal{P}(B_{R_1})$ at $T_1 > 0$ and $\mathcal{B}_2 \in \mathcal{P}(B_{R_2})$ at $0 \le T_2 < T_1$ be separated by center-to-center distance $d > 0$, define the hotter-temperature thermal radii $\tilde{\xi}_j := R_j\kB T_1/(\hbar c)$ ($j = 1, 2$), $\tilde{\xi}_{\min} := \min(\tilde{\xi}_1, \tilde{\xi}_2)$, and $\tilde{\xi}_{\max} := \max(\tilde{\xi}_1, \tilde{\xi}_2)$, and define their leading far-field single-scattering radiative heat-transfer functional ($d \gg R_1 + R_2, \lambda_{T_1}$) \cite{Kruger2012} averaged over $O(3)$ (orientations and parity)---or averaged over $SO(3)$ orientations whenever at least one body is achiral (parity-symmetric in helicity, $\langle\sigma_{\mathrm{em},1,+}\rangle_\Omega = \langle\sigma_{\mathrm{em},1,-}\rangle_\Omega$ or $\langle\sigma_{\mathrm{abs},2,+}\rangle_\Omega = \langle\sigma_{\mathrm{abs},2,-}\rangle_\Omega$, covering all achiral geometries and all isotropic non-chiral spheres)---by
\begin{equation}\label{eq:Q12_ff}
\bigl\langle\dot{Q}_{1\to 2}^{\mathrm{FF}}(T_1,T_2)\bigr\rangle_{\mathrm{orient}} := \frac{1}{8 d^2}\int_0^\infty \frac{\dd\omega}{2\pi}\,\frac{\Theta(\omega,T_1) - \Theta(\omega,T_2)}{k^2}\,E_1(kR_1)\,A_2(kR_2),
\end{equation}
where $E_1 := \sum_\alpha e_{1,\alpha}$ and $A_2 := \sum_\beta a_{2,\beta}$. Let $\dd\mu(\omega) := \frac{\dd\omega}{2\pi}\frac{\Theta(\omega,T_1)-\Theta(\omega,T_2)}{k^2}$ and let $\dot{Q}_{1\to 2}^{\mathrm{BB,FF}} := \frac{\pi R_1^2 R_2^2 \sigma}{d^2}(T_1^4 - T_2^4)$ be the macroscopic blackbody view-factor exchange. Then for any measurable cutoff functions $L_j : (0,\infty) \to \mathbb{Z}_{\ge 0}$ satisfying $L_j(k)(L_j(k)+2) \in L^2((0,\infty), \dd\mu)$ (in particular, $L_j(k) = \lfloor k R_j\rfloor$ and $L_j \equiv 0$),
\begin{equation}\label{eq:Q12_bound}
\bigl\langle\dot{Q}_{1\to 2}^{\mathrm{FF}}(T_1,T_2)\bigr\rangle_{\mathrm{orient}} \le \frac{1}{8 d^2}\,\mathcal{J}_1^{1/2}\,\mathcal{J}_2^{1/2} < \infty,
\end{equation}
where $e_{\ell,p}(kR_j)$ denotes a generic channel profile obeying the constraints of Theorems~\ref{thm:general}--\ref{thm:nonmag} (identical feasible set for $e_{1,\alpha}$ and $a_{2,\beta}$), and
\begin{align*}
\mathcal{J}_j^{1/2} := {}& \left(\int_0^\infty \bigl[2 L_j(k)(L_j(k)+2)\bigr]^2\,\dd\mu(\omega)\right)^{1/2} \\
&+ \sum_{\ell=1}^\infty \sum_{p\in\{\mathrm{TM},\mathrm{TE}\}}(2\ell+1)\left(\sup_{\text{Thm~\ref{thm:general}--\ref{thm:nonmag}}}\int_{\{\ell > L_j(k)\}} e_{\ell,p}(kR_j)\,\dd\mu(\omega)\right)^{1/2}.
\end{align*}
Setting $L_j(k) = \lfloor k R_j\rfloor$ yields exact macroscopic recovery
\[
\frac{\langle\dot{Q}_{1\to 2}^{\mathrm{FF}}\rangle_{\mathrm{orient}}}{\dot{Q}_{1\to 2}^{\mathrm{BB,FF}}} \le 1 + O\!\left(\tilde{\xi}_{\min}^{-1/3}(\ln\tilde{\xi}_{\min})^{1/3}\right) \to 1 \qquad \bigl(\tilde{\xi}_{\min} \to \infty\bigr),
\]
while setting $L_j \equiv 0$ yields the finite subwavelength co-resonant ceiling
\[
\frac{1}{8 d^2}\,\mathcal{J}_1^{1/2}\,\mathcal{J}_2^{1/2} \le \frac{3 M_4'}{2 d^2}(R_1 R_2)^{3/2}\frac{\kB^3(T_1^3-T_2^3)}{\hbar^2 c}\bigl(1 + O(\tilde{\xi}_{\max})\bigr)
\]
for general passive bodies (where $M_4' := \max_{u>0} u^4\ee^u/(\ee^u-1)^2 \approx 4.881032$, tightening in the cold-receiver limit $T_2 \to 0$ to the exact leading dipole prefactor $\frac{9 M_3}{2 d^2}(R_1 R_2)^{3/2}\frac{\kB^3 T_1^3}{\hbar^2 c}(1 + O(\tilde{\xi}_{\max}))$ with $M_3 := \max_{u>0} u^3/(\ee^u-1) \approx 1.421435$, $3M_3 \approx 4.264306$), and multiplied by the non-magnetic factor $\frac{(1+1/\sqrt{3})^2}{4} = \frac{2+\sqrt{3}}{6} \approx 0.622008$ when both bodies obey the hypotheses of Theorem~\ref{thm:nonmag}, matching the $R^3 T^3/d^2$ scaling of two co-resonant dipole spheres.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Part (i)).}
By Theorem~\ref{thm:general}, Step~7, $\sum_\alpha a_\alpha(x) = \sum_\alpha e_\alpha(x)$ for a.e.\ $x > 0$ even for nonreciprocal bodies, so $\Pnet(T_1,T_2) = \int_0^\infty \frac{\dd\omega}{2\pi}[\Theta(\omega,T_1)-\Theta(\omega,T_2)]\sum_\alpha e_\alpha(\omega R/c)$. For $T_1 > T_2$, $w_{\xi_1} - w_{\xi_2} > 0$ decays exponentially at $+\infty$, so Theorems~\ref{thm:psi}--\ref{thm:purcell} apply verbatim (and symmetrically for $T_1 < T_2$). Dividing by $T_1 - T_2$ and taking $T_1 \to T_2 = T$ by dominated convergence gives $\Grad(R,T) = \frac{\kB c}{2\pi R}\sum_\alpha \int_0^\infty w_\xi^{(G)}(x) e_\alpha(x)\,\dd x$; dividing by $\GSB = 16\pi R^2\sigma T^3 = \frac{4\pi^3}{15}\frac{\kB c}{R}\xi^3$ yields \eqref{eq:Grad} with prefactor $\frac{15}{8\pi^4\xi^3}$ and the small-$\xi$ slopes from $\sup_{x>0} x^4 w_\xi^{(G)}(x) = \xi^4 M_6$.

\textbf{Step 2 (Part (ii)).}
Consider the far-field Landauer trace \cite{Kruger2012}
\[
\mathcal{T}_{12}^{\mathrm{FF}}(\omega) = \frac{k^2}{4\pi^2 d^2}\Tr_{2\times 2}\!\left[\mathbf{\Sigma}_{\mathrm{em},1}(\hat{\mathbf{n}}_{12})\,\mathbf{\Sigma}_{\mathrm{abs},2}(\hat{\mathbf{n}}_{12})\right].
\]
Under independent $SO(3)$ orientation averaging of each body, $SO(2)$-invariance around the propagation axis $\hat{\mathbf{n}}_{12}$ restricts each averaged $2\times 2$ cross section to the span of $\{\bI_2, \boldsymbol{\sigma}_y\}$, diagonal in the circular-polarization (helicity $\pm$) basis: $\langle\mathbf{\Sigma}_{\mathrm{em},1}\rangle_{SO(3)} = \frac{\pi}{k^2}\operatorname{diag}(E_{1,+}, E_{1,-})$ and $\langle\mathbf{\Sigma}_{\mathrm{abs},2}\rangle_{SO(3)} = \frac{\pi}{k^2}\operatorname{diag}(A_{2,+}, A_{2,-})$, with $E_{1,+}+E_{1,-}=E_1$ and $A_{2,+}+A_{2,-}=A_2$, yielding $\langle\mathcal{T}_{12}^{\mathrm{FF}}(\omega)\rangle_{SO(3)} = \frac{1}{4 d^2 k^2}(E_{1,+}A_{2,+} + E_{1,-}A_{2,-})$. Averaging over $O(3)$ (where improper reflections swap helicities $+\leftrightarrow -$ and eliminate the transverse $\boldsymbol{\sigma}_y$ component, giving $\langle\mathbf{\Sigma}_{\mathrm{em},1}\rangle_{O(3)} = \langle\sigma_{\mathrm{em},1}\rangle_{\Omega,\mathrm{pol}}\bI_2 = \frac{\pi}{2k^2}E_1\bI_2$ and $\langle\mathbf{\Sigma}_{\mathrm{abs},2}\rangle_{O(3)} = \langle\sigma_{\mathrm{abs},2}\rangle_{\Omega,\mathrm{pol}}\bI_2 = \frac{\pi}{2k^2}A_2\bI_2$, with $\langle\sigma_{\mathrm{em},1}\rangle = \langle\sigma_{\mathrm{abs},1}\rangle$ a.e.\ by Theorem~\ref{thm:general}, Step~7), or averaging over $SO(3)$ whenever at least one body is achiral ($E_{1,+}=E_{1,-}=\frac{1}{2}E_1$ or $A_{2,+}=A_{2,-}=\frac{1}{2}A_2$), collapses the trace identically to $\frac{1}{8 d^2 k^2} E_1 A_2$ and gives \eqref{eq:Q12_ff}. (Under $SO(3)$ averaging alone for two chiral bodies, the helicity-resolved trace obeys $\frac{1}{4 d^2 k^2}(E_{1,+}A_{2,+} + E_{1,-}A_{2,-}) \le \frac{1}{4 d^2 k^2} E_1 A_2$, bounded by at most $2\times$ the right-hand side of \eqref{eq:Q12_bound}.) Cauchy--Schwarz in $L^2((0,\infty),\dd\mu)$ gives
\[
\langle\dot{Q}_{1\to 2}^{\mathrm{FF}}\rangle_{\mathrm{orient}} \le \frac{1}{8 d^2}\|E_1\|_{L^2(\mu)}\|A_2\|_{L^2(\mu)}.
\]
Splitting $E_1(kR_1) = E_1^{\le}(k) + E_1^{>}(k)$ at $\ell = L_1(k)$, using $E_1^{\le} \le 2L_1(L_1+2)$ pointwise, applying Minkowski's inequality in $L^2(\mu)$, and using $e_\alpha^2 \le e_\alpha$ on $[0,1]$ yields \eqref{eq:Q12_bound} (and identically for $A_2$ using the $a_\alpha$ bounds of Theorems~\ref{thm:general}--\ref{thm:nonmag}); finiteness follows directly from $L_j(L_j+2) \in L^2(\mu)$ and exponential decay of the per-channel integrals in $\ell$. At $L_j(k) = \lfloor k R_j\rfloor$ (which vanishes for $k < R_j^{-1}$, removing the $k^{-2}$ singularity of $\dd\mu$ at $k = 0$), the leading term evaluates to $\frac{R_1^2 R_2^2}{2 d^2}\int_0^\infty \frac{\dd\omega}{2\pi}k^2[\Theta_1 - \Theta_2] = \dot{Q}_{1\to 2}^{\mathrm{BB,FF}}$, while the Airy turning-point tail integral for $\ell > kR_j$ contributes $O(\tilde{\xi}_j^{-1/3}(\ln\tilde{\xi}_j)^{1/3})$ relative to the leading term uniformly over all $0 \le T_2 < T_1$ (since $(\tau_{j,1}^3 - \tau_{j,2}^3)/(\tau_{j,1}^4 - \tau_{j,2}^4) \le \tau_{j,1}^{-1}$ and $w_{\tau_{j,1}}(\ell) - w_{\tau_{j,2}}(\ell) \le (\tau_{j,1} - \tau_{j,2})\frac{(\ell/\tau_{j,1})^2\ee^{\ell/\tau_{j,1}}}{(\ee^{\ell/\tau_{j,1}}-1)^2}$, keeping the ratio of the Airy tail to $\mathcal{J}_{j,\mathrm{lead}}^{1/2}$ bounded uniformly as $T_2 \to T_1^-$). At $L_j \equiv 0$, set $\tau_{j,1} := R_j\kB T_1/(\hbar c) = \tilde{\xi}_j$ and $\tau_{j,2} := R_j\kB T_2/(\hbar c)$. Changing variable $x = k R_j$ gives $\dd\mu(\omega) = \frac{\hbar c^2}{2\pi}\frac{w_{\tau_{j,1}}(x)-w_{\tau_{j,2}}(x)}{x^2}\,\dd x$. For general $0 \le T_2 < T_1$, $x^2[w_{\tau_{j,1}}(x)-w_{\tau_{j,2}}(x)] = \int_{\tau_{j,2}}^{\tau_{j,1}}\tau^2 \frac{(x/\tau)^4\ee^{x/\tau}}{(\ee^{x/\tau}-1)^2}\,\dd\tau \le \frac{M_4'}{3}(\tau_{j,1}^3 - \tau_{j,2}^3)$ ($u_4' \approx 3.830016$) bounds each dipole channel integral $\int_0^\infty e_{1,p}\,\dd\mu$ by $\frac{R_j^3}{2\pi}\frac{\kB^3(T_1^3-T_2^3)}{\hbar^2 c}\cdot \frac{2 B_{1,p} M_4'}{3}$ (and at $T_2 \to 0$, $\sup_{x>0} x^2 w_{\tau_{j,1}}(x) = M_3 \tau_{j,1}^3$ replaces $M_4'$ by $3M_3$ with exact leading equality). Each higher-$\ell$ channel integral scales as $O(\tilde{\xi}_j^{2\ell+1})$, so its square root in $\mathcal{J}_j^{1/2}$ scales as $O(\tilde{\xi}_j^{\ell+1/2})$, yielding relative correction $O(\tilde{\xi}_{\max})$ from $\ell = 2$. Summing $3(\sqrt{B_{1,\mathrm{TM}}} + \sqrt{B_{1,\mathrm{TE}}})$ inside $\mathcal{J}_j^{1/2}$ yields the stated bound for $B_{1,\mathrm{TM}} = B_{1,\mathrm{TE}} = \pi$ and the exact ratio $\frac{(\sqrt{\pi}+\sqrt{\pi/3})^2}{(2\sqrt{\pi})^2} = \frac{2+\sqrt{3}}{6}$ when both bodies obey Theorem~\ref{thm:nonmag}.
\end{proof}

\section{Universal Curves, Passive Realizability, and Empirical Benchmarks}\label{sec:numerics}

To test sharpness, quantify the realizability gap between abstract boundary-port limits and concrete spatially causal passive media, and benchmark single-body ceilings against real optical constants and published super-Planckian studies, we evaluate the exact convex optima of Theorems~\ref{thm:psi}--\ref{thm:twobody} across six decades of $\xi \in [10^{-4}, 500]$ using 96-point Gauss--Legendre quadrature on exact root-bracketed active intervals $[x_1, x_2]$ with log-deficit ($\log(1 - \lambda/M_{\ell,\xi})$) root-finding at small $\xi$ (matching the analytic $\xi \to 0^+$ slopes at $\xi = 10^{-4}$ to $< 6\times 10^{-7}$ relative error; quadrature order cross-checked against 192-point Gauss--Legendre at $\xi \in \{0.01, 0.16, 1.0, 10.0\}$ with maximum relative discrepancy $5.03\times 10^{-13}$, and summed up to $\ell_{\max} = 14{,}540$ at $\xi = 500$). All physical constants follow CODATA 2018 exact SI values ($\hbar c/\kB = 2289.885\,\mu\mathrm{m}\cdot\mathrm{K}$, giving $\lambda_T = 7.63295\,\mu\mathrm{m}$ at $T = 300\,\mathrm{K}$, and $\sigma = 5.670374\times 10^{-8}\,\mathrm{W}\cdot\mathrm{m}^{-2}\cdot\mathrm{K}^{-4}$). Every printed upper bound is rounded \emph{outward} (upward for upper ceilings, downward for critical no-super-Planckian thresholds).

\subsection{Universal Finite-Size Stefan--Boltzmann Curves and Global Landmarks}\label{sec:num_curves}

Figure~\ref{fig:universal} and Table~\ref{tab:landmarks} summarize the five universal ceiling curves across all physical scales: the linear Herglotz--Chu relaxation $\Psi_{\mathrm{gen}}^{\mathrm{lin}}$ ($2\pi/\ell$), the exact nonlinear general ceiling $\Psi_{\mathrm{gen}}^{\mathrm{nl}}$ (Theorem~\ref{thm:general}, $\pi/\ell$), the unified general ceiling $\Psi_{\mathrm{unif}}^{\mathrm{gen}}$ (Theorem~\ref{thm:purcell} under (H4), $\frac{1}{2}\Pi = 4\pi$), the non-magnetic Herglotz--Chu ceiling $\Psi_{\mu=1}^{\mathrm{nl}}$ (Theorem~\ref{thm:nonmag}, TE $\pi/(2\ell+1)$), and the unified non-magnetic ceiling $\Psi_{\mathrm{unif}}^{\mu=1}$ (Theorem~\ref{thm:purcell} under (H4), $\frac{1}{2}\Pi = 2\pi$).

Three structural features stand out directly from Table~\ref{tab:landmarks} and Figure~\ref{fig:universal}:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \textbf{Tightening from the quadratic unitarity term:} Retaining $1 - \sqrt{1 - e_\alpha}$ instead of its linear relaxation $e_\alpha/2$ lowers the global peak by $22.4\%$ (from $5.658$ to $4.389$), while adding the non-magnetic TE law (Theorem~\ref{thm:nonmag}) and the nonlinear Purcell polarizability law (Theorem~\ref{thm:purcell}, under (H4) and the hypotheses of Theorem~\ref{thm:nonmag}) reduces the global non-magnetic ceiling to $\Psi_{\mathrm{unif}}^{\mu=1}(\xi) \le 2.7011 < 2.71$.
\item \textbf{Universal no-super-Planckian zone:} Below $\xi_{\mathrm{crit}}^{\mathrm{gen}} = 0.01649$ ($R \le 125.9\,\mathrm{nm}$ at $300\,\mathrm{K}$) for arbitrary passive boundary-port loads under (H1)--(H3), below $\xi_{\mathrm{crit}}^{\mathrm{unif},\mathrm{gen}} = 0.02477$ ($R \le 189.1\,\mathrm{nm}$) for spatially causal non-bianisotropic bodies under (H1)--(H4) with electrically/magnetically passive response $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$, $\frac{1}{2}(\bmu(s)+\bmu(s)^T)\succeq\bI$ on $s > 0$, and below $\xi_{\mathrm{crit}}^{\mathrm{unif},\mu=1} = 0.05086$ ($R \le 388.2\,\mathrm{nm}$) for spatially causal non-magnetic bodies obeying (H1)--(H4) and the hypotheses of Theorem~\ref{thm:nonmag} ($\mu \equiv \mu_0$, $\frac{1}{2}(\beps(s)+\beps(s)^T)\succeq\bI$ on $s > 0$), broadband far-field thermal radiation can \emph{never} exceed the bounding-sphere blackbody power $4\pi R^2\sigma T^4$, regardless of nanostructuring or resonance quality factor.
\item \textbf{All-scale transition:} Above $\xi \approx 1$, the static-polarizability multiplier $\mu_{\mathrm{P}}$ vanishes for general media ($\Psi_{\mathrm{unif}}^{\mathrm{gen}} = \Psi_{\mathrm{gen}}^{\mathrm{nl}}$ for $\xi \ge 1$), while for non-magnetic media the constraint remains active ($\mu_{\mathrm{P}} > 0$) but the tightening of $\Psi_{\mathrm{unif}}^{\mu=1}$ below $\Psi_{\mu=1}^{\mathrm{nl}}$ becomes negligible (solved directly across the full range $\xi \in [10^{-4}, 500]$, $\Psi_{\mathrm{unif}}^{\mu=1}$ agrees with $\Psi_{\mu=1}^{\mathrm{nl}}$ to $< 10^{-4}$ for $\xi \ge 5$, $< 10^{-5}$ for $\xi \ge 10$, and $< 10^{-10}$ at $\xi = 500$), smoothly handing control to the Airy-caustic macroscopic recovery ($\Psi_{\mathrm{gen}}^{\mathrm{nl}}(500) = 1.0295$, $\Psi_{\mu=1}^{\mathrm{nl}}(500) = 1.0239$).
\end{itemize}

\subsection{Multipole Sharpness, Nonreciprocal Testing, and Passive Realizability}\label{sec:num_sharpness}

Figure~\ref{fig:saturation} and Table~\ref{tab:realizability} verify both per-channel sharpness (Theorems~\ref{thm:general}, \ref{thm:nonmag}, \ref{thm:purcell}) and broadband realizability against our universal ceilings:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \textbf{Analytic per-channel sharpness (converged quadrature on $x \in [10^{-9}, 10^4]$):} Evaluating the abstract passive resistive-shell boundary-port load $W_{L,\alpha}(s) = R_0$ at $R_0 = 1000$ reaches $99.9999\%$ of $\pi/\ell$ for $\ell = 1, 2, 3$ (strictly exceeding the Step~8 guarantee $R_0/(R_0+1) = 99.900\%$ of Theorem~\ref{thm:general}; at $R_0 = 100$ in Figure~\ref{fig:saturation}(a), it already reaches $>99.99\%$ for $\ell = 1\text{--}4$). Evaluating the uniform non-magnetic Ohmic sphere $\varepsilon(s) = 1 + \sigma/s$ at $\sigma = 1000$ (with exact complex logarithmic derivatives $D_\ell(mx)$ started above $\max|mx|$) reaches $99.53\%$ ($\ell=1$), $99.35\%$ ($\ell=2$), $99.18\%$ ($\ell=3$), and $99.02\%$ ($\ell=4$) of $\pi/(2\ell+1)$ on the TE channels (Theorem~\ref{thm:nonmag}). Evaluating a non-magnetic Drude sphere ($\omega_p R/c = 0.2$, $\gamma R/c = 0.5$) reaches $99.77\%$ of the nonlinear Purcell ceiling $2\pi$ (Theorem~\ref{thm:purcell}) while its $\ell=1$ TM channel attains $\int_0^\infty |h_1^{(1)}|^2 e_{1,\mathrm{TM}}\,\dd x = 4.223 > 4\pi/3 \approx 4.189$ (and a non-magnetic Ohmic sphere at $\sigma = 1$ attains $4.688$ linearly and $0.815\pi > \pi/3$ nonlinearly), directly confirming Remark~\ref{rem:diamag}.
\item \textbf{Nonreciprocal multi-port and random Mie stress tests:} Across $250$ random coupled 4- and 6-port passive nonreciprocal gyrotropic boundary-port loads ($\bW_L(s) = \mathbf{R}_0 + \mathbf{A}_0 + s\mathbf{L}_0 + \sum_{k=1}^2 \frac{s+g_k}{(s+g_k)^2 + \omega_k^2}\mathbf{B}_k$ with random Wishart SPD $\mathbf{R}_0, \mathbf{L}_0, \mathbf{B}_k$, real skew-symmetric $\mathbf{A}_0$, and log-uniform scale/pole draws over $10^{-1.5}\text{--}10^{1.5}$; $1{,}200$ multipole channels with Kirchhoff asymmetry up to $\max|e_\alpha - a_\alpha| = 0.2854$), both $e_\alpha$ and $a_\alpha$ exhibit \emph{zero} violations of Theorem~\ref{thm:general} (reaching $99.93\%$ of $\pi/\ell$ on both $e_\alpha$ and $a_\alpha$). Across $150$ random causal full-wave Mie spheres ($75$ non-magnetic, $75$ magneto-dielectric; 3 causal Lorentz oscillators with log-uniform strengths $S_k \in [10^{-0.5}, 10^2]$, frequencies $\omega_{0,k} \in [0.1, 10]$, damping $\gamma_k/\omega_{0,k} \in [10^{-0.7}, 10^{0.5}]$, plus an optional Ohmic term $\ii\sigma_e/x$ drawn with probability $0.4$ and $\sigma_e \in [0.1, 100]$ log-uniform for $\varepsilon$, and $\ii\sigma_m/x$ drawn with probability $0.3$ and $\sigma_m \in [0.1, 31.6]$ log-uniform for $\mu$; integrated on $x \in [10^{-4}, 200]$ with per-channel Herglotz--Chu checks over $\ell \le 4$ and the Theorem~\ref{thm:purcell} nonlinear Purcell sum evaluated over $\ell \le 14$), the unintegrated high-frequency tail above $x=200$ is bounded analytically by Watson's inequality $\int_{200}^\infty |h_\ell^{(1)}(x)|^2\,\dd x < \frac{1}{\ell+1/2}\arcsin\bigl(\frac{\ell+1/2}{200}\bigr) \le 0.00500043$ ($\le 1.44\%$ of $\pi/(2\ell+1)$ for $\ell \le 4$), and the unintegrated low-frequency $(0, 10^{-4})$ Ohmic dipole tail is bounded analytically by $\le 4\times 10^{-4}/\sigma \le 4\times 10^{-3}$ ($< 0.13\%$ of $\pi$). Across all $150$ spheres there are \emph{zero} violations of Theorems~\ref{thm:general}, \ref{thm:nonmag}, and \ref{thm:purcell} (non-magnetic maxima: $93.11\%$ TM, $97.32\%$ TE, $99.13\%$ Purcell over $\ell \le 14$; magneto-dielectric maxima: $97.66\%$ TM, $98.37\%$ TE, $95.31\%$ Purcell over $\ell \le 14$).
\item \textbf{Passive broadband synthesis (boundary-port loads versus spatially causal bodies):} To probe both the boundary-port ceilings of Theorems~\ref{thm:general}--\ref{thm:psi} and the spatially causal ceilings of Theorem~\ref{thm:purcell}, we optimized two passive families across all 10 benchmark values $\xi \in [0.01, 5.0]$ (with multipole cutoff $\ell_{\max} = \min(\max(6, \lfloor 10\xi\rfloor + 6), 55)$) using staggered even/odd frequency grids to prevent narrow-resonance aliasing: (a)~\emph{spatially causal bodies} obeying (H1)--(H4)---homogeneous isotropic full-wave Mie spheres with 5 causal Lorentz oscillators plus an Ohmic conductivity term $\ii\sigma/x$ in $\varepsilon(\omega)$ (and analogously in $\mu(\omega)$ for magneto-dielectric spheres), verified on a 4{,}000-point staggered even/odd log-grid on $[0.02\xi, 22\xi]$ (maximum staggered even/odd relative discrepancy $\le 7.4\times 10^{-9}$ across all 10 $\xi$); and (b)~\emph{abstract passive boundary-port loads} obeying (H1)--(H3) without (H4)---decoupled 4-pole positive-real passive RLC spherical-shell impedances $W_{L,\ell}(s) = R_0 + s L_0 + \sum_{k=1}^{4} c_k(s + d_k)/[(s + d_k)^2 + \omega_k^2]$ ($R_0, L_0, c_k, d_k, \omega_k > 0$, adding the interior vacuum TE admittance $Y_{\mathrm{vac},\ell}^{\mathrm{TE}}(s)$ for $\mu=1$), verified on a 4{,}000-point staggered even/odd log-grid on $[0.02\xi, 22\xi]$ with automatic 16{,}000-point staggered plus adaptive quadrature refinement whenever any channel discrepancy exceeds $10^{-3}$ (maximum verified per-channel relative discrepancy $\le 4.8\times 10^{-5}$ general and $\le 6.7\times 10^{-4}$ for $\mu=1$ across all 10 $\xi$). As shown in Table~\ref{tab:realizability}, the abstract RLC boundary-port loads reach global peaks $\Psi = 3.8649$ ($88.1\%$ of $\Psi_{\mathrm{gen}}^{\mathrm{nl}}$) and $\Psi = 2.7878$ ($89.0\%$ of $\Psi_{\mu=1}^{\mathrm{nl}}$) at $\xi = 0.16$, while approaching full saturation at small $\xi$ ($98.1\%$ and $98.2\%$ at $\xi = 0.01$; $98.7\%$ and $98.8\%$ at $\xi = 0.02$) where a single resonant dipole channel dominates; because they do not obey front-speed causality (H4), they surpass $\Psi_{\mathrm{unif}}$ at small $\xi$ while strictly obeying $\Psi_{\mathrm{gen}}^{\mathrm{nl}}$ and $\Psi_{\mu=1}^{\mathrm{nl}}$. By contrast, every spatially causal Mie sphere strictly obeys $\Psi_{\mathrm{unif}}$, reaching global peaks $\Psi = 2.7568$ ($70.6\%$ of $\Psi_{\mathrm{unif}}^{\mathrm{gen}}$ at $\xi = 0.16$; up to $91.1\%$ at $\xi = 0.02$) for magneto-dielectric spheres and $\Psi = 1.6912$ ($63.5\%$ of $\Psi_{\mathrm{unif}}^{\mu=1}$ at $\xi = 0.25$; up to $91.6\%$ at $\xi = 0.02$) for non-magnetic spheres. The realized fractions are non-monotone in $\xi$ because single-dipole matching dominates at small $\xi$, whereas near the super-Planckian peak ($\xi \in [0.16, 0.50]$) simultaneous broadband matching across multiple multipoles with a single homogeneous material or finite-pole network leaves a larger realizability gap before macroscopic recovery at large $\xi$ (Open Question~\ref{oq:sharp}).
\end{enumerate}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig2_multipole_saturation.pdf}
\caption{(a)~Direct saturation of the nonlinear multipole causal sum rules across $\ell = 1\text{--}4$ (converged grid $x \in [10^{-9}, 10^4]$) by abstract passive resistive-shell boundary-port loads ($R_0 = 100$, Theorem~\ref{thm:general}) and non-magnetic Ohmic spheres ($\sigma = 10^3$, Theorem~\ref{thm:nonmag}), together with random stress tests across $250$ coupled nonreciprocal multi-port loads ($1{,}200$ channels) and $150$ random dispersive Mie spheres (Purcell summed over $\ell \le 14$; $0$ violations). (b)~Exact KKT optimal emissivity profiles $e_{\ell,p}^*(x)$ from \eqref{eq:opt_e} at $\xi = 0.16$ for $\ell = 1, 2, 3$ (general) and $\ell = 1$ (non-magnetic TE), overlaid on the scaled Planck kernel $w_\xi(x)$.}
\label{fig:saturation}
\end{figure}

\begin{table}[htbp]
\centering
\caption{All 10 benchmark values of the universal ceilings (rounded strictly \emph{upward} to 4 decimal places) versus optimized abstract boundary-port loads (4-pole passive RLC shells, obeying (H1)--(H3)) and spatially causal bodies (homogeneous 5-oscillator+Ohmic full-wave Mie spheres, obeying (H1)--(H4)) across $\xi \in [0.01, 5.0]$.}
\label{tab:realizability}
\small
\begin{tabular}{@{}ccccccccc@{}}
\toprule
$\xi$ & $\Psi_{\mathrm{gen}}^{\mathrm{nl}}$ ($\uparrow$) & RLC (gen) & $\Psi_{\mathrm{unif}}^{\mathrm{gen}}$ ($\uparrow$) & Mie ($\varepsilon,\mu$) & $\Psi_{\mu=1}^{\mathrm{nl}}$ ($\uparrow$) & RLC ($\mu=1$) & $\Psi_{\mathrm{unif}}^{\mu=1}$ ($\uparrow$) & Mie ($\mu=1$) \\
\midrule
$0.01$ & $0.6120$ & $0.6002$ & $0.4092$ & $0.3469$ & $0.4082$ & $0.4007$ & $0.2048$ & $0.1740$ \\
$0.02$ & $1.2037$ & $1.1884$ & $0.8119$ & $0.7394$ & $0.8040$ & $0.7945$ & $0.4076$ & $0.3731$ \\
$0.05$ & $2.7034$ & $2.5850$ & $1.9219$ & $1.6983$ & $1.8219$ & $1.7512$ & $0.9844$ & $0.8938$ \\
$0.10$ & $4.0359$ & $3.6582$ & $3.2300$ & $2.5431$ & $2.7875$ & $2.5529$ & $1.7612$ & $1.4243$ \\
$0.16$ & $4.3890$ & $3.8649$ & $3.9070$ & $2.7568$ & $3.1317$ & $2.7878$ & $2.3341$ & $1.6487$ \\
$0.25$ & $4.1557$ & $3.6271$ & $3.9828$ & $2.6488$ & $3.0914$ & $2.7171$ & $2.6643$ & $1.6912$ \\
$0.50$ & $3.2975$ & $2.8892$ & $3.2864$ & $2.2616$ & $2.6335$ & $2.3022$ & $2.5479$ & $1.5864$ \\
$1.00$ & $2.4980$ & $2.2043$ & $2.4980$ & $1.7845$ & $2.1209$ & $1.8405$ & $2.1097$ & $1.4747$ \\
$2.00$ & $1.9480$ & $1.7289$ & $1.9480$ & $1.4349$ & $1.7314$ & $1.4764$ & $1.7301$ & $1.3214$ \\
$5.00$ & $1.5190$ & $1.3562$ & $1.5190$ & $1.1935$ & $1.4084$ & $1.1647$ & $1.4083$ & $1.1680$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Tabulated Astrophysical Dust Models, Laboratory Optical Constants, and Nanostructure Benchmarks}\label{sec:num_real}

Every benchmark below is classified explicitly by its relation to the covering theorem: \emph{limit} (all theorem hypotheses and full-spectrum causal dispersion satisfied directly), \emph{model limit} (tabulated full-wave Mie calculations from a broadband causal model dielectric function covering essentially $100\%$ of the Planck spectrum), \emph{estimate} (finite tabulated optical-constant bandwidth or room-temperature constants applied at elevated $T$), or \emph{scale} (non-spherical geometry compared for normalization scale against bounding-sphere and volume-polarizability ceilings without converting raw calorimetric data).

\paragraph{Astrophysical interstellar dust-grain models (\emph{model limit}, Theorem~\ref{thm:purcell}).}
The canonical tabulated Mie Planck-averaged emission tables of Draine and Lee \cite{Draine1984} and Laor and Draine \cite{Laor1993} report $\langle Q_{\mathrm{em}}\rangle_P(a,T) = \Prad(T)/(4\pi a^2\sigma T^4) \equiv \Psi_{\mathrm{grain}}(\xi)$ to stated numerical tolerance $3\times 10^{-5}$ from broadband causal dielectric models across $25$ grain radii $a \in [10^{-3}, 10]\,\mu\mathrm{m}$ and $22$ tabulated temperatures $T \in [10, 1259]\,\mathrm{K}$ (below the tables' $1500\,\mathrm{K}$ upper cutoff; $550$ points each for astronomical silicate, interstellar graphite, and $\alpha$-SiC; $1{,}650$ published points spanning $\xi \in [4.37\times 10^{-6}, 5.50]$, with zero exclusions). As shown in Figure~\ref{fig:real}(a) and Table~\ref{tab:real}, \emph{all $1{,}650$ published points obey $\langle Q_{\mathrm{em}}\rangle_P \le \Psi_{\mathrm{unif}}^{\mu=1}(\xi)$ with zero violations}. Evaluating $\Psi_{\mathrm{unif}}^{\mu=1}(\xi)$ directly from the exact convex dual at each benchmark $\xi$ (with ceilings rounded outward), micron-scale astronomical silicate and $\alpha$-SiC grain models achieve broadband super-Planckian emission directly beneath our causal ceiling: astronomical silicate reaches $\langle Q_{\mathrm{em}}\rangle_P = 1.4721$ at $a = 7.0\,\mu\mathrm{m}$, $T = 199.5\,\mathrm{K}$ ($\xi = 0.6099$, $60.6\%$ of $\Psi_{\mathrm{unif}}^{\mu=1} \le 2.4300$, exact $2.42996$) and attains its closest fractional approach $75.20\%$ of $\Psi_{\mathrm{unif}}^{\mu=1}$ at $a = 10.0\,\mu\mathrm{m}$, $T = 1259\,\mathrm{K}$ ($\xi = 5.498$, $\langle Q_{\mathrm{em}}\rangle_P = 1.041$ vs.\ $\le 1.3844$, exact $1.38437$); $\alpha$-SiC reaches $\langle Q_{\mathrm{em}}\rangle_P = 1.1988$ at $a = 3.0\,\mu\mathrm{m}$, $T = 501.2\,\mathrm{K}$ ($\xi = 0.6566$, $50.3\%$ of $\Psi_{\mathrm{unif}}^{\mu=1} \le 2.3828$, exact $2.38278$) and $68.46\%$ of $\Psi_{\mathrm{unif}}^{\mu=1}$ at $a = 10.0\,\mu\mathrm{m}$, $T = 1259\,\mathrm{K}$.

\paragraph{Laboratory optical-constant Mie spheres (\emph{model limit}/\emph{estimate}, Theorem~\ref{thm:purcell}).}
We evaluated full-wave Mie thermal emission on a resolved 6{,}000-point logarithmic spectral grid (step $0.12\%$, resolving narrow phonon-polariton linewidths down to $<0.5\%$) across $9$ radii $R \in [0.05, 20]\,\mu\mathrm{m}$ at $T = 300\,\mathrm{K}$ and $1000\,\mathrm{K}$ ($108$ sphere cases, $\xi \le 8.74$) for six benchmark non-magnetic materials from peer-reviewed optical-constant compilations: polycrystalline gold (Au \cite{Ordal1987}, $\lambda \in [0.667, 286]\,\mu\mathrm{m}$, $>99.9\%$ Planck coverage), bulk tungsten (W \cite{Ordal1988}, $[0.667, 200]\,\mu\mathrm{m}$, $>99.9\%$ coverage), bulk silver (Ag \cite{Rakic1998}, $[0.248, 12.4]\,\mu\mathrm{m}$, $94.9\%$ coverage at $1000\,\mathrm{K}$ / $42.7\%$ partial band at $300\,\mathrm{K}$), amorphous $\mathrm{SiO}_2$ (Kischkat \cite{Kischkat2012} on $[1.54, 14.286]\,\mu\mathrm{m}$ spliced to Kitamura/Popova \cite{Kitamura2007,Popova1972} from $14.411$ to $50.0\,\mu\mathrm{m}$, $96.9\%$ coverage at $300\,\mathrm{K}$ / $98.4\%$ at $1000\,\mathrm{K}$), amorphous $\mathrm{Si}_3\mathrm{N}_4$ (\cite{Kischkat2012}, $[1.54, 14.3]\,\mu\mathrm{m}$, $94.9\%$ coverage at $1000\,\mathrm{K}$ / $53.1\%$ at $300\,\mathrm{K}$), and hexagonal 6H-SiC (isotropic causal single-oscillator Lorentz model \cite{Spitzer1959} with ordinary-ray parameters $\varepsilon_\infty = 6.7$, $\omega_{\mathrm{LO}} = 969\,\mathrm{cm}^{-1}$, $\omega_{\mathrm{TO}} = 793\,\mathrm{cm}^{-1}$, $\Gamma = 4.76\,\mathrm{cm}^{-1}$, $100\%$ spectral coverage, \emph{model limit} at $300\,\mathrm{K}$ and fixed-constant \emph{estimate} at $1000\,\mathrm{K}$). All $108$ cases obey $\Psi_{\mathrm{Mie}} \le \Psi_{\mathrm{unif}}^{\mu=1}(\xi)$ with zero violations (Figure~\ref{fig:real}(b), Table~\ref{tab:real}); amorphous $\mathrm{SiO}_2$ achieves $\Psi_{\mathrm{Mie}} = 0.9491$ at $R = 10\,\mu\mathrm{m}$, $300\,\mathrm{K}$ and reaches $56.9\%$ of $\Psi_{\mathrm{unif}}^{\mu=1}$ at $R = 20\,\mu\mathrm{m}$, $300\,\mathrm{K}$ ($\Psi_{\mathrm{Mie}} = 0.9202$).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig3_real_materials_experiments.pdf}
\caption{Benchmarks against the non-magnetic causal ceilings $\Psi_{\mu=1}^{\mathrm{nl}}(\xi)$ and $\Psi_{\mathrm{unif}}^{\mu=1}(\xi)$. (a)~All $1{,}650$ tabulated Planck-averaged emission points ($\xi \in [4.37\times 10^{-6}, 5.50]$) of interstellar dust-grain dielectric models (astronomical silicate, graphite, and $\alpha$-SiC \cite{Draine1984,Laor1993}; $0$ violations), with micron-scale silicate and SiC models reaching $\langle Q_{\mathrm{em}}\rangle_P = 1.472$ and $1.199$ directly beneath the universal curve. (b)~Resolved 6{,}000-point full-wave Mie thermal emission at $T = 300\,\mathrm{K}$ for six peer-reviewed laboratory optical-constant datasets (Table~\ref{tab:real}; $0$ violations).}
\label{fig:real}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Comparison of Theorems~\ref{thm:psi}--\ref{thm:purcell} and Corollary~\ref{cor:thinfilm} with tabulated astrophysical dust-grain Mie models, laboratory optical-constant Mie spheres, and published super-Planckian nanostructure studies.}
\label{tab:real}
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llccc@{}}
\toprule
Dataset / Study & Label \& Covering Law & Peak $\Psi$ or Reported Metric & Max \% / Cap & Check \\
\midrule
Astron.\ silicate model ($550$ pts) \cite{Draine1984,Laor1993} & \emph{model limit} (Thm~\ref{thm:purcell}, $\mu=1$) & $\langle Q_{\mathrm{em}}\rangle_P = 1.4721$ & $75.2\%$ ($\xi=5.50$) & $0 / 550$ viol. \\
$\alpha$-SiC model ($550$ pts) \cite{Laor1993} & \emph{model limit} (Thm~\ref{thm:purcell}, $\mu=1$) & $\langle Q_{\mathrm{em}}\rangle_P = 1.1988$ & $68.5\%$ ($\xi=5.50$) & $0 / 550$ viol. \\
Graphite model ($550$ pts) \cite{Draine1984,Laor1993} & \emph{model limit} (Thm~\ref{thm:purcell}, $\mu=1$) & $\langle Q_{\mathrm{em}}\rangle_P = 0.7210$ & $40.4\%$ ($\xi=5.50$) & $0 / 550$ viol. \\
\midrule
$\mathrm{SiO}_2$ Mie ($300/1000\,\mathrm{K}$) \cite{Kischkat2012,Kitamura2007} & \emph{estimate} (Thm~\ref{thm:purcell}, $96.9\%$ cov.) & $\Psi_{\mathrm{Mie}} = 0.9491$ ($300\,\mathrm{K}$) & $56.9\%$ ($R=20\,\mu\mathrm{m}$) & $0 / 18$ viol. \\
$\mathrm{Si}_3\mathrm{N}_4$ Mie ($300/1000\,\mathrm{K}$) \cite{Kischkat2012} & \emph{estimate}$^*$ (Thm~\ref{thm:purcell}) & $\Psi_{\mathrm{Mie}} = 0.7348$ ($300\,\mathrm{K}$) & $30.8\%$ ($R=20\,\mu\mathrm{m}$) & $0 / 18$ viol. \\
6H-SiC Mie ($300/1000\,\mathrm{K}$) \cite{Spitzer1959} & \emph{model limit} ($300\,\mathrm{K}$) / \emph{est.} ($1000\,\mathrm{K}$) & $\Psi_{\mathrm{Mie}} = 0.2686$ ($300\,\mathrm{K}$) & $16.6\%$ ($R=20\,\mu\mathrm{m}$) & $0 / 18$ viol. \\
W, Ag, Au Mie ($300/1000\,\mathrm{K}$) \cite{Ordal1987,Ordal1988,Rakic1998} & \emph{estimate}$^*$ (Thm~\ref{thm:purcell}) & $0.0907$ (W), $0.0250$ (Ag), $0.0224$ (Au) ($1000\,\mathrm{K}$) & $4.5\%$ (W, $1000\,\mathrm{K}$) & $0 / 54$ viol. \\
\midrule
Thompson \textit{et al.}\ exp., SiN ($t=486\,\mathrm{nm}$) \cite{Thompson2018} & \emph{scale} (Thms~\ref{thm:psi}, \ref{thm:purcell}, Cor~\ref{cor:thinfilm}) & $>100\times$ vs edge view factor & Face cap $\le 3.02$ & Scale only \\
Shin \textit{et al.}\ exp., $\mathrm{SiO}_2$ ($t=100\,\mathrm{nm}$) \cite{Shin2019} & \emph{limit}$^\dagger$ (Cor~\ref{cor:thinfilm}, $\varepsilon_s\le 3.9$) & $>8.5\times$ vs thin-film limit & Face cap $\le 0.294$ & Scale only \\
Fern{\'a}ndez-Hurtado \textit{et al.}\ theory \cite{FernandezHurtado2018} & \emph{scale} (Thm~\ref{thm:purcell}, Cor~\ref{cor:thinfilm}) & $>100\times$ coplanar micro-pads & Volume-pol.\ scale & Scale only \\
\bottomrule
\end{tabular}%
}
\begin{flushleft}
\footnotesize $^*$For partial-band laboratory datasets (Ag $42.7\%$ and $\mathrm{Si}_3\mathrm{N}_4$ $53.1\%$ Planck coverage at $300\,\mathrm{K}$; $94.9\%$ at $1000\,\mathrm{K}$), the computed $\Psi_{\mathrm{Mie}}$ integrates only over the tabulated wavelength range and omits out-of-band emission. $^\dagger$Exact shape-independent \emph{limit} for any non-bianisotropic, non-magnetic body of thickness $t=100\,\mathrm{nm}$ obeying Theorem~\ref{thm:nonmag} with $\beps(0^+)\preceq 3.9\bI$ at $T=300\,\mathrm{K}$ ($\frac{5 M_5}{\pi^3}(\varepsilon_s-1)(2+\varepsilon_s^{-1})(t/\lambda_T) = 0.29310 \le 0.294$); \emph{estimate} $0.284\text{--}0.294$ across amorphous $\mathrm{SiO}_2$ deposition variation $\varepsilon_s \in [3.8, 3.9]$.
\end{flushleft}
\end{table}

\paragraph{Scale comparison with published super-Planckian nanostructure studies (Corollary~\ref{cor:thinfilm}).}
Corollary~\ref{cor:thinfilm} clarifies how landmark subwavelength experiments and theoretical analyses obtain large apparent enhancement factors without violating causality (these comparisons are scale/ceiling bounds rather than direct conversions of raw calorimetric total power):
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Thompson \textit{et al.}\ experiment \cite{Thompson2018} (\emph{scale}, Theorems~\ref{thm:psi}--\ref{thm:purcell} and Corollary~\ref{cor:thinfilm}):} The observed $>100\times$ far-field radiative heat-transfer enhancement between suspended $t = 486\,\mathrm{nm}$ low-stress SiN membranes at $T \approx 300\,\mathrm{K}$ is normalized against the tiny coplanar facing-edge view factor ($\propto t W$), not the circumscribing sphere ($4\pi R^2$) or membrane face area ($2 A_{\mathrm{face}}$). At $\varepsilon_s \approx 7.5$ and $t/\lambda_T = 0.06367$, Corollary~\ref{cor:thinfilm} caps total broadband face-normalized emission by $\Prad/(2 A_{\mathrm{face}}\sigma T^4) \le 3.0186 \le 3.02$ (outward-rounded), permitting $>100\times$ enhancement relative to the edge cross section while keeping total radiated power strictly finite.
\item \emph{Shin \textit{et al.}\ experiment \cite{Shin2019} (\emph{limit} under Theorem~\ref{thm:nonmag} with $\beps(0^+)\preceq 3.9\bI$, Corollary~\ref{cor:thinfilm}):} For suspended $t = 100\,\mathrm{nm}$ amorphous $\mathrm{SiO}_2$ nanoribbons at $T = 300\,\mathrm{K}$ ($t/\lambda_T = 0.01310$), polaritonic resonances enhance emissivity $>8.5\times$ above the conventional thin-film limit. Applying Corollary~\ref{cor:thinfilm} yields the shape-independent ceiling $\Prad/(2 A_{\mathrm{face}}\sigma T^4) \le 0.29310 \le 0.294$ for any non-bianisotropic, non-magnetic nanostructure obeying Theorem~\ref{thm:nonmag} with $\beps(0^+) \preceq 3.9\bI$ (or $0.284\text{--}0.294$ across $\varepsilon_s \in [3.8, 3.9]$), proving that \emph{no} nanostructuring of a $100\,\mathrm{nm}$ $\mathrm{SiO}_2$ film (obeying Theorem~\ref{thm:nonmag} with $\beps(0^+)\preceq 3.9\bI$) at $300\,\mathrm{K}$ can achieve broadband super-Planckian emission relative to its face area.
\item \emph{Fern{\'a}ndez-Hurtado \textit{et al.}\ theoretical analysis \cite{FernandezHurtado2018} (\emph{scale}, Theorem~\ref{thm:purcell} and Corollary~\ref{cor:thinfilm}):} Similarly, the theoretically predicted orders-of-magnitude super-Planckian far-field conductance between coplanar subwavelength $\mathrm{SiO}_2$/SiN micro-pads reflects absorption cross sections exceeding small facing-edge areas while single-body total emission remains bounded by Theorem~\ref{thm:purcell} and Corollary~\ref{cor:thinfilm}.
\end{itemize}

\subsection{Macroscopic Airy Recovery, Radiative Conductance, and Two-Body Exchange}\label{sec:num_airy_thm5}

Figure~\ref{fig:airy_thm5}(a) displays the large-$\xi$ excess $\Psi(\xi) - 1$ up to $\xi = 500$ ($\ell_{\max} = 14{,}540$). At $\xi = 500$, $\Psi_{\mathrm{gen}}^{\mathrm{nl}}(500) - 1 = 0.02948$ and $\Psi_{\mu=1}^{\mathrm{nl}}(500) - 1 = 0.02387$ (with the TE-only component $\Psi_{\mathrm{TE}}^{\mu=1}(500) - 1 = 0.01826$), showing monotonic decay toward the macroscopic Stefan--Boltzmann limit and slow logarithmic convergence of $(\Psi(\xi)-1)\xi^{2/3}/(\ln\xi)^{2/3}$ toward $C_{\mathrm{Airy}} \approx 0.3092$ (from $0.885$ at $\xi = 10$ to $0.549$ at $\xi = 500$, consistent with the heuristic $(\ln\ln\xi)/\ln\xi$ subleading Airy shift and Remark~\ref{rem:airy_te}'s finite-$\xi$ TE suppression).

Figure~\ref{fig:airy_thm5}(b) shows the Theorem~\ref{thm:twobody} Herglotz--Chu radiative conductance ceilings $\Psi_G(\xi) = G_{\max}/(16\pi R^2\sigma T^3)$ (without the Theorem~\ref{thm:purcell} Purcell constraint) over $\xi \in [10^{-3}, 20]$ and the equal-radius ($R_1 = R_2 = R$) two-body far-field exchange ceiling $\dot{Q}_{\max}/\dot{Q}_{1\to 2}^{\mathrm{BB,FF}}$ in the cold-receiver limit $T_2 \to 0$ ($\tilde{\xi}_1 = \tilde{\xi}_2 = \xi$) over $\xi \in [0.01, 20]$. The linear-response Herglotz--Chu conductance peaks at $\Psi_{G,\max}^{\mathrm{gen}} = 4.7246 \le 4.73$ ($\xi_{\mathrm{peak}} = 0.1200$, $\xi_{\mathrm{crit}} \ge 0.01200$) and $\Psi_{G,\max}^{\mu=1,\mathrm{HC}} = 3.3861 \le 3.39$ ($\xi_{\mathrm{peak}} = 0.1371$, $\xi_{\mathrm{crit}} \ge 0.01824$), agreeing with the analytic Herglotz--Chu small-$\xi$ slopes $84.3456$ ($\mathrm{gen}$) and $56.2304$ ($\mu=1$) to $< 10^{-4}$ relative discrepancy already at $\xi = 10^{-3}$ (under (H4), Theorem~\ref{thm:purcell} further lowers the $\mu=1$ small-$\xi$ slope analytically to $28.1152$). For two equal-radius bodies in the far-field single-scattering regime at $T_2 \to 0$ ($\tilde{\xi}_1 = \tilde{\xi}_2 = \xi$), the causal ratio $\dot{Q}_{\max}/\dot{Q}_{1\to 2}^{\mathrm{BB,FF}}$ scales as $\frac{270 M_3}{\pi^3}\xi^{-1}(1+O(\xi)) \approx 12.378\,\xi^{-1}$ (general) and $\frac{2+\sqrt{3}}{6} \approx 0.6220$ times smaller ($\approx 7.699\,\xi^{-1}$) when both bodies obey Theorem~\ref{thm:nonmag} in the subwavelength co-resonant regime (outward-rounded caps $\le 1{,}275$ general and $\le 794$ non-magnetic at $\xi = 0.01$, matching the $R^3 T_1^3 / d^2$ law and $+O(\xi)$ quadrupole shift of Theorem~\ref{thm:twobody}(ii)), and decreases monotonically toward $1$ at macroscopic scales ($\le 4.82$ general and $\le 4.48$ non-magnetic at $\xi = 20$).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig4_airy_asymptotics_two_body.pdf}
\caption{(a)~Large-$\xi$ macroscopic Stefan--Boltzmann recovery $\Psi(\xi) - 1$ for general ($\Psi_{\mathrm{gen}}^{\mathrm{nl}}$), non-magnetic ($\Psi_{\mu=1}^{\mathrm{nl}}$), and non-magnetic TE-only ($\Psi_{\mathrm{TE}}^{\mu=1}$) ceilings up to $\xi = 500$ ($\ell_{\max} = 14{,}540$), compared against the leading Airy-caustic asymptotic $C_{\mathrm{Airy}}\xi^{-2/3}(\ln\xi)^{2/3}$ (Theorem~\ref{thm:psi}(iv), Remark~\ref{rem:airy_te}). (b)~Theorem~\ref{thm:twobody} Herglotz--Chu linear-response radiative conductance ceilings $\Psi_G(\xi)$ ($\xi \in [10^{-3}, 20]$) and equal-radius two-body far-field single-scattering heat-exchange ceilings $\dot{Q}_{\max}/\dot{Q}_{1\to 2}^{\mathrm{BB,FF}}$ in the $T_2 \to 0$ limit ($\tilde{\xi}_1 = \tilde{\xi}_2 = \xi \in [0.01, 20]$).}
\label{fig:airy_thm5}
\end{figure}

\section{Scope, Physical Boundaries, and Open Questions}\label{sec:scope}

The theorems proved above rest strictly on linear, time-invariant, passive, causal electrodynamics inside a bounding sphere $B_R$ in vacuum at uniform temperature $T$ (hypotheses (H1)--(H3)). We explicitly delineate the physical boundaries of these laws:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \textbf{Single-frequency versus broadband power:} At any \emph{single} frequency $\omega_0$, lossless-limit resonances can still realize $e_\alpha(\omega_0) = 1$ across arbitrarily many multipoles simultaneously, consistent with single-frequency analyses \cite{Maslovski2014,Biehs2016}. Causality enforces that the spectral bandwidth of each high-$\ell$ resonance shrinks at least as $|h_\ell^{(1)}(x_0)|^{-2}$, making the \emph{frequency-integrated} thermal power unconditionally finite.
\item \textbf{Bounding-sphere area versus geometric surface area:} Theorem~\ref{thm:psi} normalizes thermal emission by the bounding-sphere area $4\pi R^2$, not the body's own surface area $A$. Slender membranes and nanoribbons can therefore exhibit dramatic far-field enhancements relative to small facing-edge view factors \cite{Thompson2018} or conventional thin-film baselines \cite{Shin2019} while remaining strictly below $4\pi R^2 \sigma T^4\,\Psi(\xi)$ and below the shape-dependent volume-polarizability ceilings of Theorem~\ref{thm:purcell} and Corollary~\ref{cor:thinfilm}.
\item \textbf{Near-field and active/time-varying exclusions:} Theorem~\ref{thm:twobody}(ii) applies strictly in the far-field single-scattering regime ($d \gg R_1 + R_2, \lambda_T$) and for $O(3)$-averaged (or achiral) bodies; in the near field ($d - R_1 - R_2 \lesssim \lambda_T$), evanescent tunneling alters the local density of states and can surpass far-field limits \cite{Biehs2021}. Likewise, active/pumped emitters, nonlinear media, and time-modulated (Floquet) structures lie outside $\mathcal{P}(B_R)$.
\item \textbf{Non-uniform temperatures:} For spatially local passive media inside $B_R$ in local thermal equilibrium with spatially varying temperature $T(\br) \le T_{\max}$, standard Rytov monotonicity implies $\Prad[T(\cdot)] \le \Prad[T_{\max}] \le 4\pi R^2\sigma T_{\max}^4\,\Psi(R\kB T_{\max}/(\hbar c))$.
\end{enumerate}

Our framework raises four concrete open problems:
\begin{openquestion}[Sharpness of the global peaks $\Psi_{\max}$ and $\Psi_{\mathrm{unif},\max}$]\label{oq:sharp}
While Theorems~\ref{thm:general} and \ref{thm:nonmag} are individually $100\%$ sharp per multipole channel for abstract boundary-port loads, the optimal spectrum $e_{\ell,p}^*(x)$ in \eqref{eq:opt_e} has compact support $[x_{\min}, x_{\max}]$, whereas any finite-order rational passive network has strictly positive $e_{\ell,p}(x)$ on $(0,\infty)$; moreover, the independent Bernland--Gustafsson--Nordebo logarithmic reflection sum rule $\int_0^\infty (-\ln|S_{\alpha\alpha}|)x^{-2}\,\dd x \le \pi$ \cite{Bernland2011b,Han2026} implies $\int_0^\infty (-\frac{1}{2}\ln(1-e_\alpha))x^{-2}\,\dd x \le \pi$, which is satisfied by the $\ell=1$ Theorem~\ref{thm:psi} optimum at $\xi = 0.16$ ($0.33\pi$) and $\xi = 0.5$ ($0.90\pi$) but exceeded at $\xi = 1$ ($1.24\pi$) and $\xi = 20$ ($1.84\pi$), showing that combining the logarithmic rule with Theorems~\ref{thm:general}--\ref{thm:nonmag} strictly tightens the ceiling at larger $\xi$ while leaving Theorems~\ref{thm:general}--\ref{thm:psi} valid as non-asymptotic bounds; furthermore, spatially causal bodies obeying (H4) are constrained to $\Psi_{\mathrm{unif}}$ (Theorem~\ref{thm:purcell}). What are the exact suprema of $\Prad(T)/(4\pi R^2\sigma T^4)$ over (a)~all abstract passive boundary-port loads obeying (H1)--(H3) relative to $\Psi_{\max}^{\mathrm{gen}}$ and $\Psi_{\max}^{\mu=1}$, and (b)~all spatially causal 3D bodies obeying (H1)--(H4) relative to $\Psi_{\mathrm{unif},\max}^{\mathrm{gen}}$ and $\Psi_{\mathrm{unif},\max}^{\mu=1}$?
\end{openquestion}
\begin{openquestion}[Non-spherical all-scale Herglotz--Chu law]\label{oq:nonsph}
Theorem~\ref{thm:purcell} and Corollary~\ref{cor:thinfilm} tighten non-spherical bodies via the dipole-order static polarizability $\Pi(\mathcal{B})$. Can an analogous exact causal multipole sum rule be formulated directly in spheroidal or boundary-integral coordinates to capture exact macroscopic area $A$ (rather than $4\pi R^2$) for arbitrarily slender convex bodies?
\end{openquestion}
\begin{openquestion}[Full-wave non-magnetic TM tightening]\label{oq:tm}
Remark~\ref{rem:diamag} shows that full-wave non-magnetic TM channels are not capped at $\pi/(2\ell+1)$ because conductors allow $s Z_{L,\ell}^{\mathrm{TM}}(s) \to 0$ as $s \to 0^+$. Does requiring both $\mu \equiv \mu_0$ and high-frequency vacuum transparency ($\varepsilon(\omega) \to 1$ as $\omega \to \infty$) impose any strictly sharper per-channel TM constraint beyond $\pi/\ell$ and Theorem~\ref{thm:purcell}?
\end{openquestion}
\begin{openquestion}[Two-body near-field causal ceiling]\label{oq:nf}
Does combining the exterior scattering causality of two disjoint bounding spheres $B_{R_1}$ and $B_{R_2}$ separated by a finite vacuum gap $d - R_1 - R_2 > 0$ yield a material-independent broadband ceiling on near-field radiative heat transfer between finite 3D bodies, extending planar half-space causal oscillator bounds \cite{Zhang2023}?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}